\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1.02in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype,graphicx,booktabs,tikz}
\usepackage[round,authoryear]{natbib}
\definecolor{paperlink}{HTML}{115967}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink]{hyperref}
\hypersetup{pdfauthor={Liheng Ji},pdfsubject={Research draft v0.1.0. Author review in progress.},pdftitle={Tight Space Bounds for Realizability Testing under Ticketed Unlearning}}
\newcommand{\drafttitle}{Tight Space Bounds for Realizability Testing\\[3pt]under Ticketed Unlearning}
\newcommand{\byline}{Liheng Ji}
\newcommand{\statusnote}{I have not yet read the entire manuscript or independently checked every proof and citation. I used OpenAI ChatGPT extensively to develop the research questions, constructions and proofs, draft the text and write the test code. I am sharing the full draft for scrutiny. All claims are provisional.}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathcal H}
\newcommand{\XX}{\mathcal X}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\EE}{\mathcal E}
\newcommand{\FF}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\hy}{\operatorname{hs}}
\newcommand{\bits}{\operatorname{H}_2}
\newcommand{\R}{\mathbb R}
\newcommand{\Real}{\operatorname{Real}}
\newcommand{\vc}{\operatorname{VC}}
\newcommand{\ldim}{\operatorname{Ldim}}
\begin{document}
\lefthyphenmin=2\relax
\righthyphenmin=3\relax
\begin{center}
  {\sffamily\bfseries\small\color{paperlink} RESEARCH DRAFT\enspace $\cdot$\enspace v0.1.0\enspace $\cdot$\enspace 16 December 2026\par}
  \vspace{10pt}
  {\LARGE\bfseries \drafttitle\par}
  \vspace{6pt}{\large\byline\par}
\end{center}
\noindent\begingroup
\setlength{\fboxsep}{8pt}%
\colorbox{paperlink!6}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\small
\textsf{\bfseries\color{paperlink}Author's note.}\enspace\statusnote}}\par
\endgroup
\vspace{3pt}
\begin{abstract}
After one batch of deletions from a training sample, how much information is needed to decide whether some hypothesis fits the remaining records? In ticketed unlearning, the learner keeps a central state and issues one ticket per record, returned only upon deletion. We measure the larger of the state size and the maximum ticket size. At fixed error in $(0,1/2)$, constant space suffices if every inconsistency has a witness of size at most two. This draft proposes a negative answer to Open Problem~2 of Cherapanamjeri et al.\ (2025). The claimed worst-case cost rises to $\Theta(\sqrt{n\log n})$ bits when triples are allowed. For each fixed bound $h\ge3$ on the largest minimal witness (the hollow star number), we give arguments for a tight bound of $\Theta((n\log n)^{(h-2)/(h-1)})$ bits for samples of size at most $n$ on domains of size at most $n^\alpha$, for fixed $\alpha\ge2$. A deterministic scheme attains this rate. The lower bound allows constant error below one half even for intersection-closed classes with VC and Littlestone dimensions $h-1$. With at most one training mistake, deciding whether all empirical risk minimizers correctly classify a fixed retained record costs $\Theta(\sqrt{n\log n})$ bits in the worst case at $h=4$.
\end{abstract}

\section{Introduction}

Suppose a learner can prove that no hypothesis fits a training sample by exhibiting just three inconsistent records. A deletion removes one of them. The learner has lost its proof. Is there another inconsistency among the remaining records? The information needed to answer must be stored before the learner knows which records will be deleted.

In ticketed unlearning \citep{ghazi}, only users requesting deletion send their records and tickets to the server. Space is the maximum of the server state length and the longest ticket length. We study \emph{realizability testing} \citep{cg}. The server outputs one bit indicating whether any hypothesis fits the remaining records.

\textbf{Why a third record matters.}
Call a minimal inconsistent set of records a \emph{conflict}. If every conflict has at most two records, the server can count conflicts and give each user their number of incident conflicts. Subtract the returned counts. The only overcount comes from pairs whose two records were both returned, so the server can recognize and add them back. With triples, two returned records may belong to a conflict whose third member is unknown. Can different information on each ticket make up for that missing record?

The largest size of a conflict is the \emph{hollow star number} \citep{bousquet}. \citet[Open Problem~2]{cg} asked whether bounding it suffices for polylogarithmic server and ticket space for unrestricted deletion batches. We propose a counterexample at the smallest possible value, three, and give upper and lower bounds on the worst-case space for every fixed bound above two (Table~\ref{tab:main}).

\begin{table}[t]
\caption{Worst-case bits for one batch of any size, with $h$ fixed and $|\XX|\le n^\alpha$ for fixed $\alpha\ge2$. Lower bounds allow fixed error $\delta<1/2$. The first row shows upper bounds only.}
\label{tab:main}
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Bound on $\hy$ & $0<\delta<1/2$ & Deterministic \\
\midrule
$h\le2$ & $O_\delta(1)$ & $O(\log n)$ \\
$h=3$ & \multicolumn{2}{c}{$\Theta(\sqrt{n\log n})$}\\
$h=4$ & \multicolumn{2}{c}{$\Theta((n\log n)^{2/3})$}\\
All $h\ge3$ & \multicolumn{2}{c}{$\Theta((n\log n)^{(h-2)/(h-1)})$}\\
\bottomrule
\end{tabular}
\end{table}

\textbf{What the dimensions miss.}
Consider two intersection-closed classes on the same finite domain. Both have hollow star number three, VC dimension two and Littlestone dimension two. In one class, any choice of at most two positive inputs is allowed. A ticket of constant length suffices at fixed positive error. In the other, two positive inputs can force a particular hypothesis, whose validity depends on records held by users who never return. Here the server or some ticket must store $\Omega(\sqrt{n\log n})$ bits. The requests witnessing this lower bound all delete the same number of records, a vanishing fraction of the sample.

\textbf{Consequences for learning.}
A realizable sample stays realizable under every deletion. For such samples, \citet[Appendix~A]{ghazi} give efficient ticketed learning schemes for intersection-closed classes. We ask what changes when the best hypothesis makes just \emph{one} mistake. Even with a unique, publicly known initial empirical risk minimizer and both learning dimensions equal to three, predicting the new minimizer at one fixed input can require $\Omega(\sqrt{n\log n})$ bits (Corollary~\ref{cor:prediction}). We also give a geometric lower bound for affine halfspaces in three dimensions (Section~\ref{sec:geo}).

\textbf{Where the previous bounds stop.}
The ordinary star number asks how many individual labels of a realizable sample can each be flipped while preserving realizability. A hollow star has an \emph{unrealizable} center. \citet[Theorems~4.5 and~5.4]{cg} give polylogarithmic ticketed space for bounded ordinary star number, and a central scheme using $O(h^k k\log|\ZZ|)$ bits for at most $k$ deletions at hollow star number $h$, where $\ZZ$ is the labeled domain. Their low-dimensional lower bound (Theorem~3.5) has unbounded hollow star number. In their construction the private inputs all labeled zero are minimally inconsistent, since each hypothesis selects exactly one such input. Our two classes above have the same ordinary star number as well. Both contain the empty support and every singleton, so it equals the domain size.

\textbf{Proof strategy.}
For $r=h-1$, we arrange that $O_r(m)$ users collectively answer $m^r$ independent questions. The challenge is to fit those answers into $O_r(m^r/\log m)$ records while keeping both learning dimensions at $r$. We use almost disjoint set systems from the study of VC dimension under unions \citep{eisenstat}. In the other direction, we reduce the problem to testing many graphs on the same records. A direct solution stores a count for every graph on each ticket. We show how to pay essentially one bit per graph even without randomization, by placing information on endpoints that any successful deletion has to touch.

\section{Model and Main Results}\label{sec:model}

Let $\HH\subseteq\{0,1\}^{\XX}$ be a nonempty public class on a finite nonempty domain. A sample $S=(z_i)_{i=1}^N$ consists of $N\le n$ occurrences in $\ZZ=\XX\times\{0,1\}$. Write $\Real(S)=1$ if some $f\in\HH$ agrees with every occurrence. Repetitions are allowed. Write $S\setminus I$ for the sample after deleting occurrences indexed by $I\subseteq[N]$.

Training outputs $\Real(S)$, a binary state $A$ and tickets $T_1,\ldots,T_N$. For every fixed $S$ and every fixed $I$ with $|I|\le k$, the decoder given $A$ and the unordered multiset of pairs $(z_i,T_i)$ for $i\in I$ must output $\Real(S\setminus I)$ with probability at least $1-\delta$. Probabilities include training and decoder randomness. This is the specialization of \citet[Definitions~2.3--2.4]{cg} to a deterministic retraining answer. The event of a wrong answer has retraining probability zero, and the resulting error bound suffices for every event in their definition.

There is one request, chosen before seeing any random tickets. The sample size bound $n$ is public. We charge for the actual size $N$ if the decoder needs it. We charge indices wherever they are used. If $c$ and $t$ bound the worst-case lengths of $A$ and an individual ticket, the space is $\max\{c,t\}$ bits. The central model has no tickets and charges only $c$. This measures retained information per participant. The total ticket length and temporary computation space can be much larger.

A conflict is an inclusion-minimal sample with $\Real=0$. Its largest possible size $\hy(\HH)$ equals the hollow star number since deleting any one record gives a witness that flips exactly that label. We allow both labels on one input. Such a pair contains a conflict of size at most two. Identify hypotheses with their positive supports. We write $\vc$ for the largest size of a shattered set and $\ldim$ for the maximum depth of a complete binary tree of input queries in which every root-to-leaf label sequence is realized.

Unless indicated otherwise, $|\XX|\le n^\alpha$ for fixed $\alpha\ge2$, $0\le\delta<1/2$ is fixed, and logs are base two. The class can vary with $n$. For each fixed $h\ge3$, our answer to Open Problem~2 rules out a polynomial in $\log|\ZZ|$ and $\log n$ that bounds the space uniformly over classes of hollow star number $h$. All asymptotic bounds are uniform over classes and allow constants depending on $\alpha,h,\delta$. For one fixed finite class, the server could simply store a mistake count for each hypothesis.

\begin{theorem}[Arbitrary batches]\label{thm:sharp}
For fixed $h\ge3$, fixed $0\le\delta<1/2$ and $k=n$, the worst-case optimal ticketed space over $\hy(\HH)\le h$ is
\[
 \Theta\big((n\log n)^{(h-2)/(h-1)}\big)
\]
bits. Central space is $\Theta(n\log n)$. Both upper bounds are deterministic. Both lower bounds hold for intersection-closed classes with $\vc=\ldim=h-1$.
For $\hy(\HH)\le2$ the ticketed cost is $O(\log n)$ deterministically and $O_\delta(1)$ for $\delta>0$.
\end{theorem}

The lower and upper bounds are proved in Sections~\ref{sec:lower}--\ref{sec:upper}. Appendix~\ref{app:budget} separates the dependence on the deletion budget $k$ from that on $n$.

\begin{corollary}[Equal dimensions, different space]\label{cor:easy}
For fixed $r\ge2$, $k=n$ and all large $n$, there are two intersection-closed classes on the same domain with $\hy=r+1$ and $\vc=\ldim=r$. At fixed positive error, one uses $O_{r,\delta}(1)$ bits, while the other requires $\Omega((n\log n)^{1-1/r})$.
\end{corollary}
\begin{proof}
Take the hard class of Section~\ref{sec:packing} and, on its domain, all supports of size at most $r$ as the easy class. The latter shatters $r$ points, but a shattered tree cannot have $r+1$ distinct queries on the all-positive path. Apart from contradictory labels, a minimal conflict consists of $r+1$ different positive points.

An exact scheme counts how many inputs have a positive label and how many have both labels. Each ticket stores the two label counts at its input. Group returned records by input and update each affected input's contribution once. This uses $O(\log n)$ bits. For constant space, replace the first count by a polynomial test for $r+1$ distinct positive inputs and the second by a test for a conflicting pair. Appendix~\ref{app:easy} proves the claim.
\end{proof}

Intersection closure also gives a useful converse. For any intersection-closed class, $\hy\le\vc+1$. A minimal conflict cannot contain two negatives, since intersecting witnesses for their removals fits the whole conflict. Remove its negative, or one positive if all labels are positive. The remaining positives are shattered. The witness for the removed point realizes the all-positive pattern, and intersections of the other witnesses realize every pattern containing zeros. Thus Theorem~\ref{thm:sharp} gives the worst-case rate for intersection-closed classes of fixed VC dimension $r\ge2$.

\section{Many Answers from Few Tickets}\label{sec:lower}

All requests in our main lower bound draw on the same small set of users. The following information argument is adapted from \citet[Appendix~C.2]{cg}. A \emph{control} is an occurrence whose index and labeled value are fixed across all encoded samples. Its ticket may depend on the entire sample.

\begin{lemma}[Accessible information]\label{lem:info}
Let a uniform $W\in\{0,1\}^M$ determine a sample of fixed size with $m$ controls. If for every $j$ there is a deletion of controls independent of $W$ with correct answer $1-W_j$, then
\[
 c+1+m(t+1)\ge (1-\bits(\delta))M,
\]
where $\bits$ denotes binary entropy. In the central model the left side is $c+1$.
\end{lemma}
\begin{proof}
Let $V$ consist of the state and all $m$ control tickets. For each $j$, one can select the relevant tickets from $V$ and simulate the decoder. The best deterministic predictor of $W_j$ from $V$ thus has error at most $\delta$. Its error indicator and $V$ determine $W_j$, giving $H(W_j\mid V)\le\bits(\delta)$. Hence
\[
 H(V)\ge I(W;V)\ge M-\sum_j H(W_j\mid V).
\]
There are fewer than $2^{b+1}$ strings of length at most $b$. This gives the claim even for variable lengths. In fact, for every integer $b\ge0$, the number of such strings is $2^{b+1}-1\le 2^{2b}$. Using this bound instead gives
\[
 2(c+mt)\ \ge\ (1-\bits(\delta))M,
\]
which is useful when $M$ is only linear in $m$. Neither argument asks all answers to be right on one draw of $V$.
\end{proof}

\subsection{The first hard case}\label{sec:direct}

Let the inputs be the singletons and pairs of an $m$-element universe. A hypothesis indexed by $F$ with $|F|\le2$ labels $X$ positive exactly when $X\subseteq F$. The class is closed under intersection. If the union of the positive inputs contains at least three elements, at most three positives already force this. Otherwise use the union as $F$. Failure means one negative is covered by at most two positives. Three positive singletons witness $\hy=3$. Two singletons are shattered, and two different feasible positive queries force $F$, so $\vc=\ldim=2$.

Give every singleton a positive label. To encode the edge set of an arbitrary graph on these $m$ vertices, add a negative pair for every edge, padding to $\binom m2$ negative records with copies of one extra input on which every hypothesis is zero. This adds only a possible singleton conflict. Delete all positive singletons except $i$ and $j$. The surviving positives force $F=\{i,j\}$, so the answer says exactly whether edge $ij$ is absent (Figure~\ref{fig:pair}). Lemma~\ref{lem:info} gives $\Omega(m)=\Omega(\sqrt n)$ for $m=\lfloor\sqrt n\rfloor$. To impose $n\ll\min\{|\XX|,|\HH|\}$ as in \citet[Section~2]{cg}, one may take the ground set to be $[n]$ and use only the first $m$ elements for the encoding. The domain and class then each have $1+n+\binom n2\le n^2$ elements for large $n$, with the same dimensions and answers.

\begin{figure}[t]
\centering
% A negative pair is a labeled example in its own right.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{keep}{HTML}{115967}
\definecolor{bad}{HTML}{943621}
\foreach \j/\x in {1/0,2/4.05}{
\begin{scope}[xshift=\x cm]
\coordinate (a) at (0,1.42);
\coordinate (b) at (1.88,1.42);
\coordinate (c) at (1.88,0);
\coordinate (d) at (0,0);
\draw[black!65,thick] (a)--(b)--(c) (a)--(d);
\ifnum\j=1
\draw[black!65,thick] (b)--(d);
\node[keep] at (.94,-.57) {Realizable};
\else
\draw[bad,line width=1.2pt] (a)--(c);
\node[bad,fill=white,inner sep=1pt] at (.94,.71) {$13$};
\node[bad] at (.94,-.57) {Inconsistent};
\fi
\foreach \v/\l in {a/1,c/3}{
\node[circle,fill=keep,text=white,inner sep=0pt,minimum size=13pt] at (\v) {\l};
}
\foreach \v/\l in {b/2,d/4}{
\node[circle,draw=black!65,text=black!70,fill=white,inner sep=0pt,minimum size=13pt] at (\v) {\l};
\draw[black!75,line width=.75pt] ([xshift=-6pt,yshift=-6pt]\v)--([xshift=6pt,yshift=6pt]\v);
}
\end{scope}}
\end{tikzpicture}
\caption{The same deletion reads the bit for pair $13$. Circles are positive singletons. Crossed vertices are returned. Each line represents a negative pair, which stays in the sample even if an endpoint is returned. Only a line joining both surviving vertices can rule out their forced hypothesis.}
\label{fig:pair}
\end{figure}

\textbf{Relation to the halfspace construction.}
The query above has a direct antecedent in \citet[Corollary~6.4 and Appendix~F.2]{cg}. With $k=d-2$, their positive points are simplex vertices and their negatives are edge midpoints. The witness with normal $e_i+e_j$ and threshold $3/4$ selects precisely vertices $i,j$ and their midpoint. Closing these witnesses under intersection gives our class on those inputs. The full halfspace construction uses growing dimension. Restricting to the witnesses preserves the answers, and the preceding argument bounds \emph{all} minimal inconsistencies of the restricted class. This already rules out polylogarithmic space. To attain the sharp bound we must encode more than one bit per negative while retaining these dimension guarantees.

\subsection{Packing answers at fixed dimension}\label{sec:packing}

For $r=h-1\ge2$, let $\mathcal B$ be a family of blocks on $\XX$ with $|B\cap B'|<r$ for distinct blocks. Consider the supports
\[
 \HH_{\mathcal B}=\{P\subseteq\XX: |P|<r\}\cup\mathcal B.
\]
\begin{lemma}\label{lem:dim}
The class $\HH_{\mathcal B}$ is intersection-closed, with $\hy\le r+1$ and $\vc,\ldim\le r$. All bounds are attained if some block has at least $r+1$ points.
\end{lemma}
\begin{proof}
Distinct blocks intersect in a small support. Exclude opposite labels, which already have a two-record witness. Fewer than $r$ different positives can be realized by themselves. Any $r$ distinct positives force one block or already conflict. In the former case one more record witnesses any inconsistency. The all-positive path of a shattered tree cannot split after $r$ queries. Finally take $r$ positive points in one block and a further point of that block labeled negative. The sample is minimally inconsistent, and its positive points are shattered.
\end{proof}

We use the set system underlying a lower bound on the VC dimension of unions.
\begin{lemma}[\citealp{eisenstat}, Sections 3.1--3.2]\label{lem:eisenstat}
For all sufficiently large $m$ there is $\mathcal F_m\subseteq 2^{\mathbb Z_m}$ whose distinct members intersect in at most one point, such that every subset of $\mathbb Z_m$ is a union of at most $Cm/\log m$ members, for an absolute $C$.
\end{lemma}
\begin{proof}
We give a probabilistic proof of the set-system property used by \citet{eisenstat}. The idea is to draw many candidates at once and discard all pair collisions. Write $L=\log m$ and, for $1\le s\le m$, set
\[
 f(s)=\max\left\{1,\left\lfloor\frac{L}{4\log(2m/s)}\right\rfloor\right\}.
\]
We want every nonempty $S$ of size $s$ to contain a member of size at least $f(s)$. Include all singletons. Independently generate $Q=\lceil m^{4/3}\rceil$ lists, each of length chosen uniformly from $2,\ldots,\lfloor L/4\rfloor$, with entries drawn independently and uniformly from $\mathbb Z_m$.

Fix $S$ with $f(s)>1$. A list has length $f(s)$ and lies entirely in $S$ with probability at least $(s/m)^{f(s)}/L\ge m^{-1/4}/L$. The expected number of such lists is at least $m^{13/12}/L$, which grows faster than $m$. By a binomial lower-tail bound, the probability of fewer than $m$ such lists is at most $\exp(-m^{13/12}/(8L))$ for large $m$. A union bound over at most $2^m$ choices of $S$ shows that all these requirements hold simultaneously with probability tending to one.

Discard every list with a repeated entry, and both lists in any pair sharing two distinct points. The expected number discarded is
\[
 O(QL^2/m+Q^2L^4/m^2)=o(m),
\]
by choosing two positions for a repetition or two positions in each of two lists for a shared pair. By Markov's inequality fewer than $m$ lists are discarded with probability tending to one. Fix an outcome satisfying both events. The remaining lists, viewed as sets, together with the singletons have the required intersections and leave a suitable member inside every nonempty $S$.

Repeatedly remove such a member from the uncovered portion of $S$. The potential $\sum_{j=1}^s1/f(j)$ drops by at least one at each step, since $f$ is nondecreasing. Its initial value is at most $(8/L)\sum_{j=1}^m\log(2m/j)=O(m/L)$, using $\log(m!)=m\log m-O(m)$. Thus each subset is a union of $O(m/L)$ members, allowing the empty union.
\end{proof}

We will also use $m\le|\mathcal F_m|\le 1+m+\binom m2$. Representing singletons requires every singleton to be present, and no pair can occur in two members.

\textbf{From set systems to labeled samples.}
Take $r$ groups of $m$ positive controls each. A transversal chooses one from each group. Partition the $m^r$ transversals into perfect matchings indexed by $v\in\mathbb Z_m^{r-1}$. The edge with index $i\in\mathbb Z_m$ in matching $v$ is
\[
 e_{v,i}=\{(1,i),(2,i+v_2),\ldots,(r,i+v_r)\}.
\]
Create a marker $x_{v,F}$ for each $v$ and $F\in\mathcal F_m$. Set
\[
 B_{v,i}=e_{v,i}\cup\{x_{v,F}:i\in F\}.
\]
Within a matching, two blocks share no controls and at most one marker, since two common markers would give two sets containing the same pair of indices. Across matchings they share no markers and at most $r-1$ controls. Lemma~\ref{lem:dim} applies with equality, as every index occurs in some set.

To encode an arbitrary $m^r$-bit array $W$, represent each row $\{i:W_{v,i}=1\}$ by a union from Lemma~\ref{lem:eisenstat}, choosing a representation by a public rule. Include the corresponding markers as negatives, without repeats. Pad to a common size $n$ with copies of one negative point outside all blocks. All markers are part of the public domain before $W$ is chosen. Only the sample depends on $W$. Keeping only $e_{v,i}$ among the controls forces $B_{v,i}$. This block contains a negative marker exactly when $W_{v,i}=1$.

Let $\ell=\lceil\log(2n)\rceil$ and $K=\lceil(n\ell)^{1/r}\rceil$. Choose $m=\lfloor\gamma K\rfloor$ for a sufficiently small constant $\gamma>0$. Then $rm+Cm^r/\log m\le n$ for large $n$, since $\log m=\Theta_r(\log n)$. There are $rm+m^{r-1}|\mathcal F_m|+1=O_r(m^{r+1})=o(n^2)$ inputs, including the padding point. For fixed $r\ge2$ the last estimate follows from $(r+1)/r<2$. Both the domain and the class have at least $m^r=\Theta_r(n\log n)$ elements, by counting singleton markers and transversal blocks, respectively. Lemma~\ref{lem:info} gives
\[
 c+1+rm(t+1)\ge (1-\bits(\delta))m^r.
\]
Thus $c$ or $t$ is $\Omega(K^{r-1})$, while the central model needs $\Omega(n\log n)$ bits. Storing the sample attains the central bound. Every request used here deletes exactly $r(m-1)=o(n)$ occurrences, even though the bound is tight for a decoder supporting arbitrary batches.

\textbf{A single class across scales.}
One may take finite restrictions of one infinite class. Use disjoint domains for the constructions at all sufficiently large powers of two $m$. Take all their blocks together and include every support of size less than $r$ on the union. Blocks at different scales are disjoint, so Lemma~\ref{lem:dim} still applies. On the domain up to scale $m$, there are $O_r(m^{r+1})$ inputs, using a single padding value per scale. Later blocks restrict to the empty support. Rounding $m$ down to a power of two thus costs only a constant factor.

\section{A Matching Deterministic Scheme}\label{sec:upper}

View the conflicts as edges of a hypergraph on occurrences. Its rank, the maximum edge size, is at most $h$. A request succeeds in restoring consistency if and only if it hits every edge. In contrast to finding a small hitting set \citep{vb}, the decoder needs to test a \emph{given} set. It also sees the records in that set and can recognize any conflict wholly inside it.

\subsection{Two records per conflict}\label{sec:poly}

The counting scheme from the introduction uses $O(\ell)$ bits. To get constant space at fixed positive error, draw independent uniform weights $a_i$ in a fixed field $\FF$ of size greater than $2/\delta$. Give edge $e$ weight $w_e=\prod_{i\in e}a_i$. Store $Q=\sum_e w_e$ centrally and $a_i,D_i=\sum_{e\ni i}w_e$ on ticket $i$. Compute
\[
 Q-\sum_{i\in I}D_i+
 \sum_{\substack{\{i,j\}\subseteq I\\\{i,j\}\in\EE}}a_i a_j
 =\sum_{e\cap I=\varnothing} w_e,
\]
where $\EE$ is the family of conflicts. A consistent remainder gives zero. Otherwise the right side is a nonzero formal polynomial of degree at most two, since distinct edges, including those on repeated values, yield distinct monomials. For each fixed request the probability of zero is at most $2/|\FF|$ \citep{schwartz}. The integer version sets all weights to one.

\subsection{A recursion on conflict size}\label{sec:tree}

For now fix a deletion budget $1\le k\le n$. Give each occurrence a key consisting of its labeled value and an index. In the central model use the copy numbers $1,\ldots,N_z$ at each value $z$. Canonically delete the first $d_z$ copies if the request contains $d_z$ copies. This leaves the same multiset. In the ticketed model we may instead use actual indices recorded on tickets.

A node with pivots $P$ is visited only when $P\cap I=\varnothing$. It tests whether an edge of $\EE_P$ survives, where
\[
 \EE_P=\{R\subseteq[N]\setminus P:P\cup R\in\EE\}.
\]
Start with $P=\varnothing$. An empty family answers no, while an empty edge answers yes. At remaining rank one, store only the number of singleton edges. Subtract the number of returned records that complete $P$ to a minimal conflict. This is possible because the decoder knows the pivots.

At larger rank greedily build a maximal matching in $\EE_P$. On finding $k+1$ disjoint edges, store a terminal flag. Some edge must survive. Otherwise the matching endpoints form a set $C$ of at most $hk$ vertices meeting every edge. Store these keys. For each $v\in C$, build a child with pivots $P\cup\{v\}$. Return the disjunction over the children for $v\in C\setminus I$. Every surviving edge descends to such a child, and every surviving child edge extends to a surviving parent edge. The decoder complements the root answer to obtain realizability. Keeping the \emph{full} family at each child, even when edges recur across children, makes the terminal membership test local.

Stopping at rank one gives depth at most $r=h-1$ and costs $O_h(k^r L)$ central bits for $L=\lceil\log(2n|\ZZ|)\rceil$, including structure, keys and counts. For fixed $h$, enumerating conflicts is polynomial given a realizability oracle for at most $h$ records.

\textbf{Sharing a description.}\label{sec:codes}
Any $u$ of $N$ indexed pieces can recover an $s$-bit message with $O(s/u+\ell)$ bits per piece \citep{rs}. Pad injectively to a public length, appending a one followed by zeros. Over a binary extension field of word size $\lceil\log(n+1)\rceil$, use blocks of $u$ words as coefficients of degree-$<u$ polynomials. Give each user all evaluations at its own distinct nonzero point together with its index. Interpolation recovers the message.

For a first bound, retain $N$ and the initial answer centrally, and answer the empty request directly. For nonempty requests encode a central summary for each budget $\min\{2u,N\}$, for powers of two $u\le N$, with threshold $u$. Use raw storage when cheaper. The largest $u$ at most the request size suffices for any nonempty request. Each ticket costs
\[
 O_h\Big(\ell\sum_u\min\{u^{r-1},n/u\}\Big)
 =O_h(n^{1-1/r}\ell)
\]
for $r\ge2$, by geometric summation on either side of $n^{1/r}$. To reach the lower bound we must save a factor of $\ell^{1/r}$.

\subsection{Stopping one level earlier}\label{sec:sharp}

With budget $D$ the tree down to rank two has $O_h(D^{r-1})$ nodes. Each leaf has a graph of pair conflicts, possibly also singletons. All these graphs live on the same records. The predicate for a pair at leaf $P$ is simply
\[
 i,j\notin P,\quad i\ne j,\quad P\cup\{i,j\}\in\EE.
\]
We can charge the pivot records once in a shared message. Storing degrees for $g$ graphs on each ticket would still cost $O(g\ell)$ bits.

If positive error were acceptable, the fingerprints of Section~\ref{sec:poly} would need only $O_\delta(g)$ local bits, with the totals in the shared message. No union bound over graphs is needed for the final decision. If a conflict survives, fix one visited leaf witnessing it in the deterministic tree. A false declaration of consistency requires a miss at that leaf. In contrast, we will recover the exact answer for \emph{every} graph.

\begin{lemma}[Simultaneous graph tests]\label{lem:graph}
Consider $1\le g\le n^{O(1)}$ simple graphs on the same $N\le n$ occurrences. Given two indexed records of $O(\ell)$ bits and a graph's predicate, adjacency is decidable. For $1\le d_0\le n$, there is a deterministic encoding using $O(g+\ell)$ bits per occurrence and
$O(g\ell+d_0\ell^3)$ shared bits, excluding predicates. For any $|I|\le d_0$, the shared bits, predicates and returned records with their strings determine which graphs are covered by $I$.
\end{lemma}

\begin{proof}
Every cover of a graph returns at least one endpoint of each matching edge. Thus a ticket on \emph{either} endpoint can report both degrees. A vertex needed in many graphs might accumulate too many entries. We cap that load and arrange a second way to check edges near vertices that hit the cap.

Use a fixed order throughout. Each ticket includes its index. Each vertex has two counters capped at $b=\lceil g/\ell\rceil$, initially zero, never reset across graphs. Degrees always refer to the full graph.

\textbf{First pass.}
In each graph $G$, scan edges greedily, adding an edge to $M_G$ if both endpoints are unmatched in this graph and both first counters are below $b$. Write the graph index, both indexed records and both degrees on \emph{both} endpoint tickets. Increment their first counters. At $d_0+1$ edges mark the graph and stop its scan, keeping the increments. Otherwise scan to exhaustion. Store the mark and matching size for each graph.

Let $C$ be the vertices whose first counters finish at $b$. Then $b|C|\le2g(d_0+1)$. In each unmarked graph $V(M_G)\cup C$ covers every edge. An edge outside this set would have been eligible when scanned.

\textbf{Second pass.}
For each unmarked graph and each $y\in C$, choose one neighbor $x_G(y)$ whose second counter is below $b$, if possible. Write the graph index, $y$'s index and $\deg_G(y)$ on that neighbor's ticket and increment its second counter. Let $A_G$ contain the vertices $y$ assigned a neighbor. Store $|A_G|$ in the shared message and one bit $\ind\{i\in A_G\}$ on each ticket $i$ for each graph. For a marked graph set its mask bit to zero on every ticket.

Let $C'$ be the vertices whose second counters finish at $b$. We have $b|C'|\le g|C|$. For an unmarked $G$, if $y\in C\setminus A_G$, all its neighbors lie in $C'$. Store both sets of indexed records in the shared message. They need not be disjoint.

\textbf{Decoding.}
Write $U=[N]\setminus I$. Marked graphs cannot be covered. For each other graph, deduplicate returned matching entries within that graph by unordered index pair. Fewer than $|M_G|$ distinct entries certify a surviving edge. Otherwise all matched endpoints and degrees are known. For each matched $v\in U$, check
\[
 |N_G(v)\cap I|=\deg_G(v).
\]
The left side uses the stored record of $v$, the predicate and the returned records. This rules out exactly the surviving edges incident to $v$.

It remains to check vertices of $C$. Let $R_G$ contain the indices $y\in U$ named by returned second-pass entries. A surviving assigned vertex is missing from $R_G$ exactly when its chosen neighbor survives too. The decoder detects this without knowing all the assignments, since
\[
\begin{aligned}
 &|A_G|-\sum_{i\in I}\ind\{i\in A_G\}-|R_G|\\
 &\qquad=|\{y\in A_G\cap U:x_G(y)\in U\}|.
\end{aligned}
\]
A positive deficit certifies a surviving edge. Otherwise apply the degree check to $R_G$ using the records in $C$ and the returned degrees. Finally test all distinct surviving pairs in $C\times C'$ directly. These include all possible surviving edges at unassigned vertices of $C$. By the vertex cover property these tests suffice, and each failure witnesses a surviving edge.

\textbf{Space.}
Pad both local lists to $b$ entries each, with graph index zero for an unused entry and indices $1,\ldots,g$ for graphs. A ticket contains $g$ assignment bits, an index and $2b$ slots of $O(\ell)$ bits, totaling $O(g+\ell)$ bits. The shared counts and records cost $O((g+|C|+|C'|)\ell)$ bits, since
\[
 |C|\le 2g(d_0+1)/b\le4d_0\ell,\qquad
 |C'|\le g|C|/b\le4d_0\ell^2 .\qedhere
\]
\end{proof}

\subsection{Accounting for every bit}\label{sec:combine}

Take $D=\min\{k,K\}$, $K=\lceil(n\ell)^{1/r}\rceil$ and $u_0=\ell^3$. For sufficiently large $n$, $u_0\le K\le n$. Train once for all request sizes $d=|I|$ below. The server stores $N$ and the initial answer. Omit layers with no possible requests.

\textbf{Small requests, $d<u_0$.}
Keep a central summary of budget $\min\{u_0,k,N\}$ with canonical copy numbers. Its cost is $O_h(\ell^{3r+1})$ bits.

\textbf{Intermediate requests, $u_0\le d\le D$.}
Build the tree at budget $D$ down to rank two using actual indices. It has at most $G_*=\sum_{j=0}^{r-1}(hD)^j=O_h(D^{r-1})$ nodes. Keep the terminal flags, including flags for $D+1$ disjoint edges. At each rank-two leaf store the number of residual singleton edges separately, even when pairs are also present. Subtract one for each returned occurrence that completes the pivot set to a minimal conflict. At a visited leaf, a surviving edge exists exactly when the remaining count is positive or the pair graph is uncovered. Apply Lemma~\ref{lem:graph} to all $g\le G_*$ pair graphs with $d_0=D$, omitting this step if $g=0$. Use only results at visited leaves, whose pivots all survived.

Charge the tree, indexed pivots, flags, counts and shared graph description to one message. Each nonroot node stores its parent index and its new pivot key. Following parent links recovers all pivot records for the leaf predicate. Number the graphs in leaf order. Every node needs only $O_h(\ell)$ bits since $G_*$ is polynomial in $n$. Pad to the public bounds, using at most $\min\{N,4D\ell\}$ and $\min\{N,4D\ell^2\}$ record slots for $C,C'$ respectively, reserving index zero for padding. Keep $g$ in the server header. Encode the message at threshold $u_0$. Each ticket gives its index, local graph string and one coded piece. Its total length is
\[
 O_h\left(G_*+\ell+\frac{G_*\ell+D\ell^3}{\ell^3}\right)
 =O_h(D^{r-1}).
\]
The ticket fields have public widths or widths determined by the header. Inside the recovered message, counts determine the boundaries between lists.

\textbf{Large requests, $d>D$.}
Here $D=K$. Encode the entire indexed sample at threshold $K$. Each piece costs $O(n\ell/K+\ell)=O(K^{r-1})$ bits.

The layers coexist on each ticket. Their lengths add, and the server stores just the small-request summary and the header. For $k=n$, $K^{r-1}$ dominates the small-request cost for fixed $r$. This proves Theorem~\ref{thm:sharp}. The choice of $K$ balances two opposing costs. The number of graphs grows as $K^{r-1}$, whereas the cost of recovering the entire sample falls as $n\ell/K$.

\section{What Changes After One Mistake?}\label{sec:pred}

Let $\Delta(S)$ be the fewest mistakes made on $S$ by any $f\in\HH$. An empirical risk minimizer (ERM) is a hypothesis in $\HH$ attaining this minimum. If $\Delta(S)=0$, every subsample is realizable. Suppose instead that $\Delta(S)\le1$. We ask two questions about the remaining sample $U=S\setminus I$.

First, is $U$ realizable? Second, fix a labeled occurrence $a$ at training time and require that it be retained. Its value and label may be public. Let $J_a(U)=1$ if \emph{every} ERM on $U$ correctly classifies $a$. The second task outputs this bit at training and after deletion, using the same ticket interface. It asks whether the correct prediction is forced, independently of tie-breaking. This is related to reliable prediction under corruptions \citep{blum}, where the cost is the size of a certificate for a test label. Here the information has to be distributed before the deletion is known.

\begin{theorem}[One training mistake]\label{thm:one}
Fix $h\ge3$, $k=n$ and $0<\delta<1/2$. Over $\hy(\HH)\le h$ and $\Delta(S)\le1$, the optimal worst-case ticketed space for \emph{each} question is
\[
\begin{cases}
 \Theta(\sqrt{\log n}), & h=3,\\
 \Theta((n\log n)^{(h-3)/(h-2)}), & h\ge4.
\end{cases}
\]
For fixed $h\ge4$ the same rates hold at zero error. The lower bounds hold for intersection-closed classes with $\vc=\ldim=\max\{3,h-1\}$, exactly one initial mistake and a unique initial ERM.
\end{theorem}

With both learning dimensions fixed at three, raising $h$ from three to four changes the space from sublogarithmic to polynomial.

\subsection{Two realizability tests suffice}

Since $\Delta(U)\le1$, we have
\[
 J_a(U)=\Real(U)\ \lor\ \neg\Real(U\setminus\{a\}).
\]
Indeed, for inconsistent $U$ a minimizer can err at $a$ exactly when some hypothesis fits every other record. Run one scheme on $S$ and another on $S\setminus\{a\}$, giving each other occurrence its two tickets. The same deletion applies to both. Use error at most $\delta/2$ in each. The server need not retain the designated record or its ticket.

To test $\Real(U)$, observe that a single mistake of an optimal hypothesis hits every conflict. A matching of conflicts therefore has size at most one. In Section~\ref{sec:combine} the first branching factor is at most $h$ and subsequent factors are $O_h(D)$. For $h\ge4$, balancing $D^{h-3}$ against $n\ell/D$ gives the asserted deterministic bound. Appendix~\ref{sec:near} proves this for the general promise $\Delta(S)\le p$.

For $h=3$ the desired cost can be smaller than one input. Fix an occurrence hitting every conflict in an inconsistent sample. If it lies in $u=\lceil\sqrt{\ell}\rceil$ triples disjoint outside it, split its record into $u$ chunks. Give each chunk to both other endpoints of its triple. When the occurrence survives, any successful request must return every chunk. If no such packing exists, $O(u)$ pivots suffice to tabulate the needed pair corrections. Appendix~\ref{sec:near3} implements this idea with local indices and one polynomial test.

\subsection{A public initial minimizer}

For $h\ge4$, modify Section~\ref{sec:packing}. Put $r=h-1$. Use one positive control $a$ in the first group and $m$ in each of the remaining $r-1$ groups. Apply the matching construction on the remaining groups, adjoining $a$ to every block. Add a block $B_0$ containing precisely the other controls. Two transversal blocks share at most $r-1$ points, since within a matching they share $a$ and at most one marker, and $r\ge3$. Each meets $B_0$ in $r-1$ points. Lemma~\ref{lem:dim} still applies.

The support $B_0$ errs only at $a$. Every other hypothesis misses at least two controls for large $m$, so the initial ERM is unique and independent of the hidden bits. Every query keeps $a$ and the selected transversal of the other groups. The realizability bit is again $1-W_e$. Since $B_0$ fits everything except $a$, we also have $J_a(U)=\Real(U)$. Choosing $m=\lfloor\gamma(n\log n)^{1/(r-1)}\rfloor$ for small $\gamma>0$ gives $m^{r-1}$ bits, $O_r(m)$ controls and $O_r(m^{r-1}/\log m)$ negative marker records in the sample. The public domain contains $O_r(m^r)$ possible markers. Lemma~\ref{lem:info} gives the required bound.

\textbf{Why three is different.}
Set $m=\lfloor\sqrt{\log n}\rfloor$. Use two sets of controls $L=\{l_i\}_{i=1}^m$ and $R=\{r_j\}_{j=1}^m$, a distinguished point $a$, and one marker $x_W$ for every binary $m\times m$ matrix. Include the support $C=L\cup R\cup\{a\}$. The other supports contain at most one point of each of $L$, $R$ and the marker set, and nothing else. Include all such supports except triples $\{l_i,r_j,x_W\}$ with $W_{ij}=1$.

This class is intersection-closed. A positive $a$ or two distinct positives from the same control group force $C$. Failure is then witnessed by at most one further record. Two distinct positive markers conflict. Apart from opposite labels and impossible singletons, in all remaining cases the positive set itself works unless it is a forbidden triple. Every proper subset of a forbidden triple is allowed. An allowed triple is shattered, and any three distinct feasible positives determine a unique support. Thus $\hy=\vc=\ldim=3$.

Give positive labels to all controls and the one marker $x_W$. For the $J_a$ task include also the positive record $a$. Pad to $n$ using copies of an always-negative point. The domain has at most $2m+2^{m^2}+2\le n^2$ points for large $n$. In both versions $C$ is the unique initial minimizer, missing just the marker. A query keeps exactly $l_i,r_j$ among the controls. Without $a$, the realizability bit is $1-W_{ij}$. With $a$, $C$ still misses the marker, while an ERM missing $a$ exists precisely when $W_{ij}=0$. Thus $J_a(U)=W_{ij}$. By Lemma~\ref{lem:info}, complementing the output when needed, the $2m$ control tickets and the state require $\Omega_\delta(m^2)$ bits in total. Thus $\max\{c,t\}=\Omega_\delta(m)$, proving Theorem~\ref{thm:one}.

\subsection{Predicting a single minimizer}\label{sec:erm}

In the last construction $C$ is optimal on every queried remainder containing $a$, yet testing agreement is hard. In fact, under $\Delta(S)\le1$ and $h=3$, predicting \emph{some} ERM's label at a public labeled $a$ needs only constant space at fixed positive error. Ties may be resolved freely. A fixed retraining rule could instead prefer to err at $a$ whenever optimal, making its correctness equivalent to $J_a=1$.

If an initial ERM fits $a$, always predict the true label. That ERM remains optimal on any inconsistent remainder, and every ERM fits $a$ on a consistent one.

Otherwise $S\setminus\{a\}$ is realizable, so every conflict contains $a$. Remove $a$ from each conflict. The resulting edges have size at most two and their membership can be checked using the public $a$. An empty edge makes every remainder inconsistent. Otherwise use Section~\ref{sec:poly}. Predict the true label exactly when the remainder is declared realizable. If it is inconsistent, a hypothesis fitting all records except $a$ is optimal.

For $h\ge4$, the lower bound can force the same prediction from every minimizer.

\begin{corollary}\label{cor:prediction}
Let $k=n$, fix $0\le\delta<1/2$, and consider classes with $\hy(\HH)\le h$ for fixed $h$. For $h\ge4$ and $\Delta(S)\le1$, predicting the label of any ERM on one designated retained point can require $\Omega((n\log n)^{(h-3)/(h-2)})$ bits. Without the one-mistake promise, for $h\ge3$ and a retained point specified with the request, the lower bound is $\Omega((n\log n)^{(h-2)/(h-1)})$.
\end{corollary}
\begin{proof}
Use the $h\ge4$ construction above for the first claim and Section~\ref{sec:packing} for the second. Keep first-group controls single and duplicate every other record. Delete both copies together. The target $a_e$ is the one surviving first-group control. When $W_e=0$ every ERM fits it. When $W_e=1$ the $r-1$ other surviving controls form a legal support missing only $a_e$. Fitting $a_e$ forces at least one other error and hence two errors counting copies. Every ERM therefore predicts $1-W_e$. Start with at most $\lfloor n/2\rfloor$ records. The pool in Lemma~\ref{lem:info} at most doubles. In the first case the target is fixed and $B_0$ remains the unique initial ERM.
\end{proof}

Repetition also appears in \citet[Appendix~G.1]{cg}. Here two copies suffice. Under their distributional guarantee, retraining a proper ERM assigns zero probability to the wrong prediction, so unlearning assigns it probability at most $\delta$. A constant allowance for excess risk could absorb the one-record gap.

\section{Affine Halfspaces in Fixed Dimension}\label{sec:geo}

For affine halfspaces in three dimensions, deleting $k$ of $N=\Theta(k^2)$ records can require $\Omega(\sqrt N)$ ticketed bits. The construction uses three lists of positive points on coordinate axes. Deleting suffixes of the lists specifies three thresholds, one for each coordinate of the separating normal. A single negative point can exclude that choice while allowing all other choices. In \citet[Theorem~6.3]{cg}, the deletion budget is bounded by the dimension. Here it grows at fixed dimension.

\begin{proposition}\label{prop:half}
Fix $d\ge2$. For every $k\ge1$, on a finite domain in $\R^d$ there are samples of size $N=d(k+1)+1+\binom{k+d-1}{d-1}$ for which $k$ deletions require $\Omega_{d,\delta}(k^{d-1})$ central bits and $\Omega_{d,\delta}(k^{d-2})$ ticketed space for affine halfspace realizability.
\end{proposition}
\begin{proof}
Write a classifier as $\ind\{w\cdot x\ge b\}$. Put $g(a)=1+2(k+1)a-a^2$, increasing at integers $0,\ldots,k$. Include a negative origin and $d(k+1)$ positive controls $e_j/g(a)$, $j\in[d]$, $0\le a\le k$. Correctly classifying the origin requires $b>0$, so normalize $b=1$.

Index bits by $s\in\{0,\ldots,k\}^d$ with $\sum_j s_j=(d-1)k$. The deficits $k-s_j$ sum to $k$, giving $\binom{k+d-1}{d-1}$ choices. For each such $s$ define
\[
 \begin{aligned}
 G(s)&=(g(s_1),\ldots,g(s_d)),\\
 u_{s,j}&=(k+1-s_j)^{-1},\quad R_s=u_s\cdot G(s),\\
 x_s&=u_s/(R_s-1/(k+1)).
 \end{aligned}
\]
The denominator is positive since $d\ge2$. For bit one include the negative point $x_s$, and for bit zero include an extra negative origin.

To read bit $t$, delete controls with $a>t_j$, exactly $k$ records. The remaining controls force $w_j\ge g(t_j)$. If bit $t$ is one, $u_t\cdot w\ge R_t$ contradicts the negative label at $x_t$. Otherwise set $w=G(t)$. For $s\ne t$, the quadratic gives
\[
 u_s\cdot G(t)=R_s-\sum_j\frac{(t_j-s_j)^2}{k+1-s_j}
 \le R_s-\frac{2}{k+1}.
\]
The linear term vanishes since $\sum_j(t_j-s_j)=0$, and at least two integer coordinates differ. Thus every other negative point is correctly classified. With $M=\binom{k+d-1}{d-1}$ and $m=d(k+1)$ controls, the sharpened count in the proof of Lemma~\ref{lem:info} gives $\max\{c,t\}\ge(1-\bits(\delta))M/(2(m+1))$. This includes $d=2$, for which $M$ is only linear in $m$. With no tickets the same count gives $c\ge(1-\bits(\delta))M/2$. All coordinates are rational with $O_d(\log(2k))$ bits.
\end{proof}

\section{Scope and Open Questions}\label{sec:discussion}
\textbf{What tickets reveal.}
Large requests in our upper bound recover the entire sample. Appendix~\ref{sec:privacy} quantifies the cost of hiding information about other records from a coalition seeing only its own tickets and records. For $h=3$, coalitions of size $O((n\log n)^{1/4})$ can be protected without changing the optimal order of space. This does not guarantee secrecy against the server or physical erasure.

\textbf{Deletion budgets.}
Theorem~\ref{thm:budget} gives matching ticketed bounds once $k^{h-2}$ dominates the additive polylogarithmic term and the domain is polynomial in $n$. At the other extreme, Theorem~\ref{thm:short} gives the tight domain-independent rate for sufficiently long records. Its lower bound accounts for the information present in the deleted records themselves. Appendix~\ref{app:erm} treats the distinct task of returning a full ERM after a constant number of deletions.

\textbf{Which classes admit short tickets?}
Corollary~\ref{cor:easy} rules out a characterization by the three dimensions alone. A natural next question is whether the number of independent answers accessible from a fixed subset of users also controls the upper bound. For unrestricted batches, at $h=2$ exact testing costs between $\Omega(\log\log n)$ and $O(\log n)$ bits (Appendix~\ref{sec:ctz}). At $h=3$ with one mistake the exact bounds are $\Omega(\sqrt{\log n})$ and $O(\log n)$. Intermediate budgets also remain open. A sequence of adaptive deletions would additionally require updating the state or tickets after each request.

\section*{Impact Statement}
A system can agree with retraining on a particular decision while retaining information about individual records. In our schemes, tickets can contain information about people other than their holders, and the decoder can reconstruct the original sample. A successful test therefore provides no evidence that a user's data have been erased. The privacy guarantee studied here limits only what a specified group of users can infer from its own tickets and records. Deploying such encodings would require separate safeguards for the server and for information revealed during decoding.

\section*{AI Disclosure Statement}
OpenAI ChatGPT was used extensively to develop the research questions, derive constructions and proofs, search and synthesize prior work, write verification code, prepare the figure and draft the manuscript. AI-assisted checks included rederiving arguments, looking for counterexamples, comparing claims with the cited papers and enumerating small instances. The finite checks cover selected algebraic identities, graph tests, encodings and predictions. They do not verify the full scheme end to end or establish the asymptotic claims. These AI-assisted checks do not constitute independent human verification of the proofs or citations.

\bibliography{refs}

@inproceedings{bousquet,
  author    = {Bousquet, Olivier and Hanneke, Steve and Moran, Shay and Zhivotovskiy, Nikita},
  title     = {Proper Learning, {Helly} Number, and an Optimal {SVM} Bound},
  booktitle = {Proceedings of the 33rd Conference on Learning Theory},
  volume    = {125},
  series    = {Proceedings of Machine Learning Research},
  pages     = {582--609},
  publisher = {PMLR},
  year      = {2020},
  url       = {https://proceedings.mlr.press/v125/bousquet20a.html}
}

@inproceedings{cg,
  author    = {Cherapanamjeri, Yeshwanth and Garg, Sumegha and Rajaraman, Nived and Sekhari, Ayush and Shetty, Abhishek},
  title     = {The Space Complexity of Learning-Unlearning Algorithms (Extended Abstract)},
  booktitle = {Proceedings of the 38th Conference on Learning Theory},
  volume    = {291},
  series    = {Proceedings of Machine Learning Research},
  pages     = {1185--1193},
  publisher = {PMLR},
  year      = {2025},
  url       = {https://proceedings.mlr.press/v291/cherapanamjeri25b.html},
  note      = {All numbering refers to the full version, \href{https://arxiv.org/abs/2506.13048}{arXiv:2506.13048}}
}

@article{eisenstat,
  author    = {Eisenstat, David},
  title     = {{$k$}-Fold Unions of Low-Dimensional Concept Classes},
  journal   = {Information Processing Letters},
  volume    = {109},
  number    = {23--24},
  pages     = {1232--1234},
  year      = {2009},
  doi       = {10.1016/j.ipl.2009.09.005},
  note      = {\href{https://www.davideisenstat.com/cv/Eisenstat09union.pdf}{Author's version}, Sections~3.1--3.2}
}

@inproceedings{ghazi,
  author    = {Ghazi, Badih and Kamath, Pritish and Kumar, Ravi and Manurangsi, Pasin and Sekhari, Ayush and Zhang, Chiyuan},
  title     = {Ticketed Learning--Unlearning Schemes},
  booktitle = {Proceedings of the 36th Conference on Learning Theory},
  volume    = {195},
  series    = {Proceedings of Machine Learning Research},
  pages     = {5110--5139},
  publisher = {PMLR},
  year      = {2023},
  url       = {https://proceedings.mlr.press/v195/ghazi23a.html}
}

@article{leon,
  author    = {Le{\'o}n S{\'a}nchez, Omar and Ovchinnikov, Alexey},
  title     = {On Bounds for the Effective Differential {Nullstellensatz}},
  journal   = {Journal of Algebra},
  volume    = {449},
  pages     = {1--21},
  year      = {2016},
  doi       = {10.1016/j.jalgebra.2015.10.009},
  note      = {See \href{https://arxiv.org/abs/1508.07508}{Proposition~2.3} and the \href{https://doi.org/10.1016/j.jalgebra.2018.01.037}{corrigendum}, \emph{Journal of Algebra}, 502:506--514, 2018}
}

@article{ms,
  author    = {McEliece, R. J. and Sarwate, D. V.},
  title     = {On Sharing Secrets and {Reed--Solomon} Codes},
  journal   = {Communications of the ACM},
  volume    = {24},
  number    = {9},
  pages     = {583--584},
  year      = {1981},
  doi       = {10.1145/358746.358762}
}

@inproceedings{moreno,
  author    = {Moreno Soc{\'i}as, Guillermo},
  title     = {An {Ackermannian} Polynomial Ideal},
  booktitle = {Applied Algebra, Algebraic Algorithms and Error-Correcting Codes},
  series    = {Lecture Notes in Computer Science},
  volume    = {539},
  pages     = {269--280},
  publisher = {Springer},
  year      = {1991},
  doi       = {10.1007/3-540-54522-0_116}
}

@article{rs,
  author    = {Reed, I. S. and Solomon, G.},
  title     = {Polynomial Codes over Certain Finite Fields},
  journal   = {Journal of the Society for Industrial and Applied Mathematics},
  volume    = {8},
  number    = {2},
  pages     = {300--304},
  year      = {1960},
  doi       = {10.1137/0108018}
}

@article{schwartz,
  author    = {Schwartz, J. T.},
  title     = {Fast Probabilistic Algorithms for Verification of Polynomial Identities},
  journal   = {Journal of the ACM},
  volume    = {27},
  number    = {4},
  pages     = {701--717},
  year      = {1980},
  doi       = {10.1145/322217.322225}
}

@article{vb,
  author    = {van Bevern, Ren{\'e} and Smirnov, Pavel V.},
  title     = {Optimal-Size Problem Kernels for {$d$-Hitting Set} in Linear Time and Space},
  journal   = {Information Processing Letters},
  volume    = {163},
  pages     = {105998},
  year      = {2020},
  doi       = {10.1016/j.ipl.2020.105998}
}

@article{bns,
  author    = {Babai, L{\'a}szl{\'o} and Nisan, Noam and Szegedy, M{\'a}ri{\'o}},
  title     = {Multiparty Protocols, Pseudorandom Generators for Logspace, and Time-Space Trade-Offs},
  journal   = {Journal of Computer and System Sciences},
  volume    = {45},
  number    = {2},
  pages     = {204--232},
  year      = {1992},
  doi       = {10.1016/0022-0000(92)90047-M}
}

@article{vw,
  author    = {Viola, Emanuele and Wigderson, Avi},
  title     = {Norms, {XOR} Lemmas, and Lower Bounds for Polynomials and Protocols},
  journal   = {Theory of Computing},
  volume    = {4},
  number    = {7},
  pages     = {137--168},
  year      = {2008},
  doi       = {10.4086/toc.2008.v004a007}
}

@inproceedings{blum,
  author    = {Blum, Avrim and Hanneke, Steve and Pabbaraju, Chirag and Saless, Donya},
  title     = {Proofs as Explanations: Short Certificates for Reliable Predictions},
  booktitle = {Proceedings of the 38th Conference on Learning Theory},
  volume    = {291},
  series    = {Proceedings of Machine Learning Research},
  pages     = {401--420},
  publisher = {PMLR},
  year      = {2025},
  url       = {https://proceedings.mlr.press/v291/blum25a.html},
  eprint    = {2504.08377},
  archivePrefix = {arXiv}
}
\bibliographystyle{plainnat}
\clearpage
\appendix
\section{Constant Space for the Class of Small Supports}\label{app:easy}
We complete the proof of Corollary~\ref{cor:easy}. Fix $r\ge2$ and a field $\FF$ of cardinality greater than $(r+1)/\delta$. Give each occurrence $i$ an independent uniform weight $\xi_i\in\FF$. Write $P_x$ and $N_x$ for the sums of the weights on positive and negative occurrences of input $x$, respectively. The ticket of occurrence $i$ at $x$ contains $(\xi_i,P_x,N_x)$. The server stores
\[
 Q=\sum_x P_x N_x,\qquad
 F(t)=\prod_x (1+tP_x)\pmod{t^{r+2}} .
\]
Group returned records by input. For each such $x$ read $P_x,N_x$ once and subtract the returned weights of the two labels to obtain $P'_x,N'_x$. Replace $P_xN_x$ by $P'_xN'_x$ in $Q$. In $F$, divide by $1+tP_x$ and multiply by $1+tP'_x$. The inverse in the truncated polynomial ring is $\sum_{j=0}^{r+1}(-tP_x)^j$. Untouched inputs need no update.

Return one exactly when the new $Q$ and the coefficient of $t^{r+1}$ in the new $F$ both vanish. If the remainder is realizable, both vanish identically. If some input has both labels, $Q$ contains a distinct monomial for each surviving contradictory pair, so it is a nonzero formal polynomial of degree two. If more than $r$ distinct inputs have positives, the coefficient test has a distinct monomial for each choice of one positive occurrence at each of $r+1$ different inputs. Its polynomial is nonzero of degree $r+1$. Fix either violated condition for the given sample and request. False acceptance requires that particular polynomial to vanish, which has probability at most $(r+1)/|\FF|$ \citep{schwartz}. All strings contain $O_r(1)$ field elements, and occurrence indices are unnecessary.

\section{Bounds for a Given Deletion Budget}\label{app:budget}

Let $1\le k\le n$ be the maximum allowed batch size. The following bounds explain where the cost of unrestricted deletion is first attained. The small-budget term in the upper bound comes from the explicit deterministic construction. We do not claim it is necessary.

\begin{theorem}[Deletion budgets]\label{thm:budget}
Fix $r=h-1\ge2$, $\ell=\lceil\log(2n)\rceil$, $K=\lceil(n\ell)^{1/r}\rceil$ and $D=\min\{k,K\}$. For classes with $\hy(\HH)\le h$, the worst-case lower bounds and deterministic upper bounds in Table~\ref{tab:budget} hold. The lower bounds allow any fixed $\delta<1/2$.
\end{theorem}
\begin{table}[h]
\centering
\caption{Space in bits under a deletion budget. Proposition~\ref{prop:central} gives the sharp central result at zero error. Theorem~\ref{thm:short} gives a complementary bound when $k$ is small.}
\label{tab:budget}
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Lower bound & Deterministic upper bound\\
\midrule
Central, at most $k$ deletions & $\Omega(D^r)$ & $O(\min\{k^r,n\}\ell)$\\
Ticketed, at most $k$ deletions & $\Omega(D^{r-1})$ & $O(D^{r-1}+\ell^{3r+1})$\\
Ticketed, arbitrary deletions & $\Omega(K^{r-1})$ & $O(K^{r-1})$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
The upper bounds follow from Sections~\ref{sec:tree} and~\ref{sec:combine}, using raw storage when cheaper in the central case. For the lower bounds use Section~\ref{sec:packing} with $m=\lfloor\gamma D\rfloor$ for a sufficiently small constant $\gamma$ depending on $r$. Then $r(m-1)\le k$. For large $m$ we have $rm+Cm^r/\log m\le n$ because $x^r/\log x$ is eventually increasing and $(\gamma K)^r/\log(\gamma K)=O_r(\gamma^r n)$. The construction uses $O_r(n+m^{r+1})=o(n^2)$ inputs. Applying Lemma~\ref{lem:info} gives the first two lower bounds. Set $k=n$ for the last row.

For bounded $D$, choose one transversal in a fixed sufficiently large construction. Include its $r$ positive controls, an extra positive control in its first group and either a negative marker of the selected block or a neutral negative. Initially two positive controls in the same group prevent realizability. Deleting the extra control distinguishes the samples. Thus even one allowed deletion can force positive space.
\end{proof}
\section{Distance to Realizability}\label{sec:near}
If the training sample is realizable, every deletion leaves it realizable. Let $\Delta(S)$ be the minimum number of mistakes on $S$ over $\HH$. Equivalently, this is the fewest occurrences whose removal restores consistency, hence the minimum size of a set hitting all conflicts. We impose $\Delta(S)\le p$ on the original sample and allow a single request of arbitrary size. The bounds $n,p$ are public.

\begin{theorem}[Distance to consistency]\label{thm:near}
Fix an integer $r=h-1\ge2$ and $0<\delta<1/2$. Put $L_0=\log(2n)$, $\ell=\lceil L_0\rceil$, $R=nL_0$ and $b=\min\{p,R^{1/r}\}$. Uniformly over integers $1\le p\le n$, the optimal worst-case ticketed space for $\hy(\HH)\le h$ under $\Delta(S)\le p$ is
\[
 \begin{cases}
 \Theta\big(\min\{\sqrt R,\max\{p,\sqrt{p L_0}\}\}\big),&r=2,\\[2pt]
 \Theta\big(b(R/b)^{(r-2)/(r-1)}\big),&r\ge3 .
 \end{cases}
\]
The upper bounds admit decoders that accept every consistent remainder with probability one. For $r\ge3$ the rate holds at zero error, even for intersection-closed classes with VC and Littlestone dimensions $r$. For $r=2$ a deterministic upper bound is $O(\min\{\sqrt R,p\ell,p+\ell^3\})$, matching the displayed rate when $p\ge\ell^3$.
\end{theorem}

With one training mistake the rates for $h=3$ and $h=4$ are $\Theta(\sqrt{\log n})$ and $\Theta(\sqrt{n\log n})$ at fixed positive error. Both lower bounds hold with \emph{exactly} one mistake on every sample.

\subsection{Higher ranks}
\textbf{Upper bound.} For $r\ge3$ set $\kappa=(R/b)^{1/(r-1)}$ and $K=\lceil\kappa\rceil$. Since $R^{1/r}\le\kappa\le R^{1/(r-1)}$, we have $\ell^3\le K\le n$ uniformly for large $n$. Use the construction of Section~\ref{sec:combine} with this cutoff. A root matching has at most $p$ edges, since a set of at most $p$ mistakes meets every edge. A nonterminal root also has at most $K$ matching edges. Thus the tree down to rank two has the public size bound
\[
 G_*=1+h\min\{p,K\}\sum_{j=0}^{r-2}(hK)^j=O_h(bK^{r-2}).
\]
Indeed $b=p$ for $p\le R^{1/r}$, and otherwise $K=\lceil b\rceil$. Use this bound when padding the message. Since $bK^{r-2}\ge K$, Lemma~\ref{lem:graph} and coding at threshold $\ell^3$ cost $O_h(bK^{r-2})$ per ticket. The small-request summary costs $O_h(\ell^{3r+1})$, absorbed since $bK^{r-2}\ge R^{(r-2)/(r-1)}$. The raw-data cost is $O(R/K+\ell)=O(bK^{r-2})$.

\textbf{Lower bound.} Use $a_0=\lfloor b\rfloor$ controls in the first group and $m=\lfloor\gamma\kappa\rfloor$ in each of the other $r-1$ groups for a small constant $\gamma>0$. Fix the first control and a cyclic matching on the last $r-1$ groups as in Section~\ref{sec:packing}. For each of the $a_0m^{r-2}$ choices use a separate copy of $\mathcal F_m$. Each block consists of its transversal and its incident markers. Add a block $B_0$ containing precisely all controls outside the first group.

Two blocks from the same choice share at most the first control and one marker, hence at most $2\le r-1$ points. Different choices share no markers and at most $r-1$ controls. Each transversal block meets $B_0$ in $r-1$ points. Since $|B_0|=(r-1)m\ge r+1$ for large $n$, Lemma~\ref{lem:dim} gives equality in all three dimensions. Use positive controls, negative markers and neutral negative padding as before. The hypothesis $B_0$ makes $a_0\le p$ mistakes. Every other support misses at least $a_0+(r-1)m-r>a_0$ controls. Thus $\Delta(S)=a_0$. Every query retains a first-group control, ruling out $B_0$ and preserving all $a_0m^{r-1}$ independent answers.

Here $a_0=O_r(m)$ for fixed $\gamma$ and $\log m\ge L_0/(2r)$ for large $n$. The sample uses at most $Ca_0m^{r-1}/\log m\le 2Cr\gamma^{r-1}n$ marker records. They fit with the $O_r(m)$ controls for sufficiently small $\gamma$. The domain has size $O_r(n+Rm)=o(n^2)$ since $m=O(\sqrt R)$. Lemma~\ref{lem:info} gives $\Omega(R/m)=\Omega(bK^{r-2})$.

\subsection{Rank three with one-sided error}\label{sec:near3}
\textbf{Lower bound.} Write $J=\min\{\sqrt R,\max\{p,\sqrt{pL_0}\}\}$ and use $m=\lfloor J/4\rfloor$ controls. Partition their unordered pairs into blocks of $w=\lfloor\log n\rfloor$ pairs, except possibly the last. For each block $U$ and vector $v\in\{0,1\}^U$, make a point $x_{U,v}$. Forbid the triple consisting of the two controls of $e$ and $x_{U,v}$ whenever $e\in U$ and $v_e=1$. Hypotheses are indicators of sets containing no forbidden triple. Absent contradictory labels, the positive set itself works unless it contains a forbidden triple. Thus the class is intersection-closed and has hollow star number three for large $n$. This general construction shatters all controls. For $p=1$, Section~\ref{sec:pred} supplies a separate construction with both learning dimensions equal to three.

Draw independent uniform bits $W_e$ for all $\binom m2$ pairs. Include all controls and the marker $x_{U,W|_U}$ for each block, all positive. There are $s=\lceil\binom m2/w\rceil$ markers. Since $w\ge L_0/2$ for large $n$, $s\le\lceil n/16\rceil$. Thus $m+s\le n$ and $m+2^w s\le n^2$. For $p\ge L_0$ remove the $m\le p$ controls to restore consistency. For $p<L_0$ remove the $s\le\lceil p/16\rceil\le p$ markers instead. Retaining just the two controls of a target pair $e$ and all markers gives answer $1-W_e$. Lemma~\ref{lem:info} with the $m$ public controls yields $\Omega(m)=\Omega(J)$.

\textbf{Forcing exactly $p$ mistakes.} For $p\le\sqrt R$, let $B$ be the control domain if $p\ge L_0$ and the entire marker domain otherwise. The number $t$ of sample points in $B$ is $m$ or $s$, respectively, so $t\le p$ independently of $W$. Add $p-t$ fixed new positive points to both $B$ and the sample. Add a disjoint set $H$ of $p$ public positive helper points to the sample. Forbid all pairs in $H\times B$ in addition to the original triples. No new pair lies inside an original triple. The same positive-set argument gives hollow star number three. The sample contains $p$ disjoint forbidden pairs, and removing its $p$ points of $B$ solves all conflicts. Every request used to read a bit also deletes $H$. The extra points in $B$ cause no further constraints. Since $p=O(m)$ and $p\le\sqrt R=o(n)$, the public pool of $m+p$ controls and helpers still has size $O(m)$ and both size bounds hold with room to spare.

\textbf{Upper bound.} For $p\ge\sqrt R$ use Theorem~\ref{thm:sharp}. Otherwise let $A_0$ be a set of at most $p$ occurrences meeting all conflicts, for example the mistakes of an optimal hypothesis. Put
\[
 u=\lceil\sqrt{L_0/p}\rceil,\qquad T=pu=\Theta(\max\{p,\sqrt{p L_0}\}).
\]
One record can take more than $T$ bits. We arrange that a request either reveals the necessary records or certifies a surviving conflict.

Start with $C=\varnothing$. Process $a\in A_0$ in a fixed order. Greedily select up to $u$ disjoint pairs outside $A_0\cup C$ that each form a conflict with $a$. Stop earlier only on exhaustion. Add the selected endpoints to $C$. Mark $a$ if $u$ pairs were selected. All selected pairs across all steps are disjoint. Write $M$ for the marked occurrences and $P=A_0\cup C$. Then $|P|\le p+2pu\le3T$.

\textbf{Structural property.} Any conflict containing two occurrences outside $P$ is a triple with its third member in $M$. Indeed it must meet $A_0$. If its sole member $a\in A_0$ were unmarked, the outside pair would still have been available at the end of $a$'s scan, contradicting exhaustion.

\textbf{Local slots.} Assign distinct slots in $[3T]$ to $P$, reserving slot zero for all other occurrences. The server stores the initial answer and a table distinguishing unused slots, $C$, $A_0\setminus M$ and $M$. Each ticket gives its slot. The table uses two bits per slot. The decoder can identify exactly which marked slots were returned.

\textbf{Deterministic recovery.} Use a fixed public $L_z=\lceil\log|\ZZ|\rceil$ bit representation of a labeled record. Pad each marked record to $u\lceil L_z/u\rceil$ bits and split it into $u$ equal chunks. For each $a\in M$ and $j\in[u]$, place the triple
\[
 \big(\text{slot of }a,\ j,\ \text{chunk }j\text{ of }z_a\big)
\]
on the tickets of \emph{both} endpoints of its $j$-th selected pair. Global disjointness gives at most one entry per ticket. An absent entry has a separate flag. Since $pu^2\ge L_0$ and $L_z=O(L_0)$, a chunk has $O(1+L_0/u)=O(T)$ bits. Its two identifiers cost $O(\log(2T))$ bits.

For a deleted marked occurrence its returned record is available. For every surviving marked slot collect its chunks, ignoring duplicate copies with the same slot and chunk number. If any chunk is missing, both endpoints of its selected pair survive along with the marked occurrence. The decoder correctly returns zero. Otherwise every marked record, including its label, is known exactly. The empty request may use the initial answer directly.

\textbf{One polynomial test.} Draw independent uniform weights $\xi_i$ for the occurrences from a fixed field $\FF$ of size $>3/\delta$. Give each ticket its own weight and keep the weights of $M$ centrally in slot order. For occurrence sets $D$ write
\[
 w(D)=\sum_{e\in\EE:\,D\subseteq e}\ \prod_{i\in e}\xi_i .
\]
Keep $w(\varnothing)$ centrally. Ticket $i$ stores $w(\{i\})$ and $w(\{i,j\})$ for each $j\in P$ distinct from $i$, in slot order with zeros for unused or self entries. For a request $I$ compute
\[
 Z=w(\varnothing)-\sum_{i\in I}w(\{i\})
 +\sum_{\{i,j\}\subseteq I}w(\{i,j\})
 -\sum_{\{i,j,k\}\subseteq I}w(\{i,j,k\}).
\]
A pair with a slotted endpoint uses the entry on the other ticket, just once even if both have slots. For two outside occurrences the structural property gives
\[
 w(\{i,j\})=\xi_i\xi_j
 \sum_{a\in M:\,\{a,i,j\}\in\EE}\xi_a .
\]
The sum must include \emph{deleted} marked occurrences. If $a,i,j$ all return, omitting a deleted $a$ here changes the coefficient of its triple from $1-3+3-1=0$ to $1-3+2-1=-1$. Triple terms are the product of the three returned weights if the returned records form a minimal conflict, and zero otherwise. Each membership test uses only three labeled records and the public class. Repeated values retain separate occurrences. Only chunk copies are deduplicated.

By inclusion--exclusion, $Z=\sum_{e\in\EE:\,e\cap I=\varnothing}\prod_{i\in e}\xi_i$. Return one exactly when $Z=0$. A consistent remainder always passes. For any fixed inconsistent remainder reaching this step, the polynomial has degree at most three and distinct monomials. Recovery is deterministic and independent of the weights. The probability of acceptance is at most $3/|\FF|<\delta$ by \citet{schwartz}. No union bound over marked slots or requests is used. Each ticket and the server use $O_\delta(T)$ bits, with no global indices.

\textbf{Finding a cover.} An optimal hypothesis is unnecessary. The union of a maximal matching of conflicts hits every conflict and has size at most $3p$. Replacing the cover size bound by $3p$ in the construction above changes costs by only a constant factor. This uses just tests on at most three records.

\subsection{A deterministic bound at rank three}\label{sec:nearexact}
We prove the zero-error bound in Theorem~\ref{thm:near}. Theorem~\ref{thm:sharp} gives $O(\sqrt R)$. For $O(p\ell)$ take $u=1$ in Section~\ref{sec:near3} and evaluate the same formula over the integers with all weights one. It counts surviving conflicts exactly. Each count fits in $O(\ell)$ bits since there are at most $\sum_{j=1}^3\binom Nj$ conflicts. There are $O(p)$ slots and each ticket carries at most one whole marked record.

\textbf{Obtaining $O(p+\ell^3)$.} For $d=|I|<\ell$, use the central summary of Section~\ref{sec:upper} with budget $\min\{\ell,N\}$, costing $O(\ell^3)$ bits. The empty sample needs only its answer. For $d\ge\ell$, handle singleton and pair conflicts separately by the exact counts of Section~\ref{sec:upper}. Take a cover $A_0$ of size at most $p$. For each pivot $a\in A_0$ let $G_a$ have edges $\{i,j\}$ with $a,i,j$ distinct and $\{a,i,j\}\in\EE$. Only graphs of surviving pivots need to be covered. This is an equivalence even when several pivots lie in the same triple. Put $g=|A_0|$ and omit the graph layer if $g=0$ or $N<\ell$.

\textbf{Grouping by matching size.} Compute an ordinary maximal matching of size $m_a$ in each $G_a$. Set $u_j=2^j\ell$ for $j\ge0$ with $u_j\le N$. Group zero contains graphs with $m_a<2\ell$. Group $j\ge1$ contains those with $u_j\le m_a<2u_j$. Write $g_j$ for the group sizes. The server stores $N$ and the sizes in $O(\ell^2)$ bits. Number pivots consecutively by group. Every ticket includes its occurrence index and its pivot number (zero for nonpivots). Thus even before receiving a group's description, the decoder knows which of its pivots survived.

\textbf{Global counters.} Process groups in increasing order with the two counters of Lemma~\ref{lem:graph}, both capped at $B=\lceil g/\ell\rceil$. Never reset either counter. In each group perform the first pass for its graphs \emph{to exhaustion}, without marking or stopping early. Write $C_j$ for all vertices saturated in the first counter by the end of this pass. For the group's graphs run the second pass on $C_j$ and let $C'_j$ be all vertices saturated in the second counter so far. Freeze both sets for this group's decoder. The endpoints of each graph's constrained matching together with $C_j$ form a vertex cover, and each unassigned $y\in C_j$ has all its neighbors in $C'_j$. These are exactly the two properties used by the unmarked decoder of Lemma~\ref{lem:graph}. The local lists across all groups and the $g$ assignment bits cost $O(g+B\ell)=O(p+\ell)$ per ticket.

\textbf{Sizes of the shared descriptions.} The ordinary matching endpoints form a vertex cover, so every matching of $G_a$ has at most $2m_a<4u_j$ edges in group $j$. Put $S_j=\sum_{i\le j}g_i u_i$. The cumulative increments give
\[
 |C_j|\le 8S_j/B,\qquad |C'_j|\le B^{-1}\sum_{i\le j}g_i|C_i|\le 8gS_j/B^2 .
\]
For each nonempty group encode its indexed pivots, per-graph matching and assignment counts and both sets of indexed records at threshold $u_j$ by Section~\ref{sec:codes}. Pad the sets to the integer parts of the bounds above, capped at $N$. The header determines all widths. For $u_j\le d$ recover the group's data and use Lemma~\ref{lem:graph} on surviving pivots. Its unmarked tests work for any $d$. If $u_j>d$, then $j\ge1$ and every surviving pivot in that group certifies a conflict by $m_a\ge u_j>d$.

Finally, $\sum_j S_j/u_j=\sum_i g_i\sum_{j\ge i}2^{i-j}\le2g$. The total cost of coded pieces per ticket is
\[
 O\left(\ell^2+\ell\sum_j\frac{g_j+8S_j/B+8gS_j/B^2}{u_j}\right)
 =O\left(\ell^2+g+\ell\left(\frac gB+\frac{g^2}{B^2}\right)\right)=O(p+\ell^3).
\]
Together these layers give the claimed deterministic bound. All thresholds and capacities use fixed parameters or the charged header. The least expensive of the three bounds can be chosen from $n,p$ alone.

\section{Privacy Against Coalitions of Ticket Holders}\label{sec:privacy}
An erasure code can expose a training sample to a sufficiently large group. We quantify a separate privacy condition. Fix the sample size $N$ as public. Call a scheme \emph{perfectly private against $q$ ticket holders} if, for any set of at most $q$ indices, the joint law of their tickets is identical on any two samples of size $N$ that agree at those indices. The coalition sees only its own tickets and records. This condition gives no secrecy against the server and no guarantee about the state after answering a request.

\begin{theorem}[Perfect ticket privacy]\label{thm:privacy}
Fix $h\ge3$, $r=h-1$, $K=\lceil(n\ell)^{1/r}\rceil$ and $0\le q\le n$. For arbitrary deletions and polynomial-size domains as in Section~\ref{sec:model}, the optimal worst-case space over classes with $\hy(\HH)\le h$ under this privacy condition is
\[
 \Theta\left(\max\{K^{r-1},\min\{q,K\}^r\}\right).
\]
The upper bound is exact and uses private randomness at training. The lower bound permits fixed error below $1/2$, even for intersection-closed classes with VC and Littlestone dimensions $r$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:sharp} gives the first term. For $Q=\min\{q,K\}$ sufficiently large choose $m=\lfloor\gamma Q\rfloor$ controls per group in Section~\ref{sec:packing}, with $\gamma>0$ small enough that $rm\le q$ and all records fit. Let $T$ be the pooled tickets of the $rm$ controls. Their records and indices are fixed, so privacy gives $I(W;T)=0$. Lemma~\ref{lem:info}'s argument then implies
\[
 (1-\bits(\delta))m^r\le I(W;A,T)=I(W;A\mid T)\le H(A)\le c+1.
\]
Thus the server itself needs $\Omega(Q^r)$ bits. Bounded $Q$ is covered by the first term.

For the upper bound, $q=0$ is immediate and for $q\ge K$ we can store all records centrally. Take $1\le q<K$. We describe the masking operation used twice below. Injectively pad each deterministic ticket to a public width $w$ at least $\lceil\log(n+1)\rceil$. Over $\mathrm{GF}(2^w)$ sample a uniform polynomial $P$ of degree below $q$ and add $P(i)$ to the ticket at the $i$-th of $N$ distinct nonzero field points. A Vandermonde matrix has full row rank on any at most $q$ such points. The masked tickets observed by the coalition are therefore jointly uniform.

\textbf{Requests of size at most $2q$.} Run the exact scheme of Theorem~\ref{thm:budget} with budget $\min\{2q,n\}$. The server stores its state and the $q$ coefficients of its mask. The width can be chosen as $w=O(q^{r-1}+\ell^{3r+1})$. The total server cost is $O(q^r+K^{r-1})$. Indeed when $q^{r-1}\ge\ell^{3r+1}$ the extra cost is $O(q^r)$, and otherwise it is polylogarithmic in $n$.

\textbf{Larger requests.} Independently mask the deterministic arbitrary-deletion tickets, with width $w'=O(K^{r-1})$. Store the base state at the server. To distribute the $q$ mask coefficients, place them in the high $q$ coefficients of a polynomial of degree below $2q$, with $q$ fresh uniform low coefficients. Give each user its evaluation as one extra field word \citep{ms}. Any $2q$ evaluations recover the mask. Any $q$ or fewer are jointly uniform even conditional on the entire mask, so including them preserves privacy of the masked tickets. If $N\le2q$ this layer is unnecessary.

Include the public index in each ticket. All widths and layer choices depend only on public parameters. Fresh randomness makes the two views independent conditional on the data. Their joint law is data-independent, and each decoder recovers its original tickets exactly.
\end{proof}

For $h=3$ the ordinary space bound persists up to $q=O((n\log n)^{1/4})$. At $q$ of order $\sqrt{n\log n}$ the server alone can require $\Omega(n\log n)$ bits.

\section{The Two Smallest Ranks}\label{sec:ctz}
\subsection{A quantitative lower bound for Count-to-Zero}
\citet[Sections~4--6]{ghazi} ask for a quantitative lower bound for Count-to-Zero (CtZ). The decoder receives tickets for some of $m$ identical records and must decide whether any record survives. The public parameter is the bound $n$ on $m$. As in their Appendix E, $m$ itself is unknown and the decoder observes an unordered multiset without free occurrence identifiers. If $m$ were public, counting the returned tickets would suffice.

Use the classical Ackermann function $A(0,x)=x+1$, $A(j+1,0)=A(j,1)$ and $A(j+1,x+1)=A(j,A(j+1,x))$. Write $F_1(t)=2t$, $F_{j+1}(t)=F_j^{\,t-1}(2)$ with superscripts denoting iteration. Following \citet[Definition 9]{ghazi}, let $\lambda(n)=\min\{t\ge1:F_t(t)\ge n\}$.

\begin{proposition}[Count-to-Zero]\label{prop:ctz}
If an exact scheme for $1\le m\le n$ has at most $s$ possible central states and $t$ ticket symbols, then $n\le A(s+t,1)-2$. The optimal maximum bit length of state and ticket is $\log\lambda(n)+O(1)$, also when $m=0$ is allowed. For $\hy(\HH)\le1$ and a deletion budget $1\le k\le n$, the worst-case exact ticketed realizability cost is $\log\lambda(k)+O(1)$.
\end{proposition}
\begin{proof}
The combinatorial input is the following classical result of \citet{moreno}, stated in \citet[Proposition 2.3]{leon}. If nonnegative integer vectors $v_i$ of dimension $D$ have coordinate sum $b+i-1$ and $v_i\not\le v_j$ coordinatewise whenever $i<j$, the maximum sequence length is $A(D,b-1)-b$.

For each $m$ choose any state and full ticket assignment in the support of training. Form the ticket histogram and append a one-hot indicator of the state. The resulting vector has degree $m+1$. If $v_i\le v_j$ for $i<j$, the state is identical and deleting all $i$ records produces the same view as deleting a proper submultiset from $j$. The correct answers differ. This is impossible also with zero-error randomness since both views occur with positive probability. Apply the cited result with $D=s+t$ and $b=2$.

For $j\ge2$, induction gives $A(j,x)=F_{j-1}(x+3)-3$. Consequently $\lambda(n)\le s+t+4$. If each binary string has length at most $w$, then $s+t<2^{w+2}$, proving the lower bound. Conversely, for $T$ ticket symbols and a single state on nonempty inputs, the same classical result with $b=1$ gives histograms of every size up to $A(T,0)-1$ forming an antichain. Give out the corresponding multiset. Declare empty exactly when the returned histogram equals a full histogram on the list. A proper submultiset cannot be on the list. Taking $T=\lambda(n)+3$ suffices since $F_{j+1}(3)=F_j(4)$ and $F_j(4)\ge j+4$ for $j\ge1$, so $F_{j+2}(3)=F_j(F_j(4))\ge F_j(j)+4$. One extra state handles the empty input. This also agrees in order with the constructive upper bound of \citet[Theorem 10]{ghazi}.

The rank-one assertion uses the convention that opposite labels on one input are allowed in a conflict. At rank one, mark the records that are inconsistent on their own. The decoder recognizes them from their labels and inputs. If more than $k$ are marked, one special state suffices since every allowed deletion leaves a marked record. Otherwise run CtZ with bound $k$ on the marked records, ignoring all other tickets. Conversely, use a singleton class and $m$ copies of one incorrectly labeled point, for $1\le m\le k$. Every CtZ request on these records is legal, so the lower bound with parameter $k$ applies. Here only the size bound $n$, not the actual sample size, is free to the decoder.
\end{proof}

\textbf{Implication for learning.} By the reduction in \citet[Lemma 17 and Appendix E]{ghazi}, the lower bound also holds for their exact learning task on every nontrivial class. Choose a label disagreeing with the predictor selected on empty data and repeat that single example. Its predicted label after deletion detects whether any example remains. This argument assumes a fixed prediction on the empty sample and exact agreement with retraining. An arbitrary choice of an ERM on empty data need not give this prediction.

\subsection{A separation at rank two}
The rank-two constant bound for positive error in Section~\ref{sec:poly} cannot hold at zero error. The decoder sees an input when its owner requests deletion. We recover these inputs successively, adapting the decoding idea of \citet[Appendix~D.1]{cg}.

\begin{proposition}\label{prop:two}
At $h=2$, exact ticketed realizability can require $\Omega(\log(1+\min\{k,\log n\}))$ bits on domains of size at most $n^2$.
\end{proposition}
\begin{proof}
Take $m=\lfloor\min\{k/2,\log n\}\rfloor$. Use $m$ controls and a marker $x_{i,v}$ for each $i\in[m]$, $v\in\{0,1\}^m$. Forbid the pair of control $j$ and marker $x_{i,v}$ when $v_j=1$. Hypotheses are indicators of sets containing no forbidden pair. The positive set itself works unless it contains a forbidden pair or there are opposite labels. Thus $\hy(\HH)=2$. The domain has $m+m2^m\le n^2$ points for large $n$.

For an arbitrary $M\in\{0,\ldots,m\}^m$, take all controls and one marker per layer $i$, with vector $v^{(i)}_j=\ind\{M_j\ge i\}$. Every record has label one. Pool the state and all $2m$ tickets, with the records initially hidden except for the public controls. For each $b=0,\ldots,m-1$ and each $j$, delete the first $b$ markers together with all controls other than $j$. The answer is one precisely when $M_j\le b$. These queries use at most $2m-2\le k$ deletions. At step $b$ all deleted marker inputs are known from earlier steps. The answers reveal $v^{(b+1)}$. Thus the pooled strings determine $M$.

For zero error, a tuple of strings in the support must yield the correct answer almost surely for every fixed request. There are finitely many requests, so the same reasoning applies to randomized schemes. Counting strings gives $c+1+2m(t+1)\ge m\log(m+1)$, proving the result for growing $m$. For bounded $k$, use a class with an always-negative point and a separate forbidden pair to keep $\hy=2$. Use two copies of the impossible positive or one such copy and a compatible record. Deleting the first record distinguishes the samples.
\end{proof}

\section{Deletion Budgets and the Role of Domain Size}\label{sec:budgets}
\subsection{Exact central space}
\begin{proposition}\label{prop:central}
For fixed $r=h-1\ge2$ and $1\le k\le n$, the optimal worst-case exact central space is $\Theta(\min\{k^r,n\}\log(2n))$ on polynomial-size domains as in Section~\ref{sec:model}.
\end{proposition}
\begin{proof}
The upper bound is in Section~\ref{sec:upper}. For the converse put $m=\max\{1,\lfloor\min\{k,n^{1/r}\}/(4r)\rfloor\}$ and $s=\lfloor n/2\rfloor$. Use $r-1$ groups of $m$ controls and $s$ address points. For each transversal $e$ of the groups and $x\in[s]$, create a marker $y_{e,x}$ and forbid the set $e\cup\{x,y_{e,x}\}$. Take indicators of all sets avoiding these forbidden sets. As in Proposition~\ref{prop:two}, this gives hollow star number $r+1$. There are $(r-1)m+s+sm^{r-1}\le n^2$ points for large $n$.

Choose independently an $m$-set $A_e\subseteq[s]$ for each $e$. Include all controls, all addresses and the markers $y_{e,x}$ with $x\in A_e$, all positive. They fit since $(r-1)m+s+m^r\le n$. To test $A_e=B$ for any $m$-set $B$, delete controls outside $e$ and the addresses of $B$. This costs $(r-1)(m-1)+m\le k$. The remainder is consistent exactly when $A_e\subseteq B$, equivalently $A_e=B$. The deleted records are public. Distinct arrays therefore require disjoint supports of the central state. Thus $c+1\ge m^{r-1}\log\binom{s}{m}\ge m^r\log(s/m)$, as required. This construction can have large VC dimension.
\end{proof}

\subsection{A bound independent of the domain}\label{sec:domain}
The additive polylogarithmic term in Table~\ref{tab:budget} can dominate the cost for small budgets. We now consider how large the space can become when the inputs themselves can be very long. The model still supplies deleted records to the decoder at no space cost.

\begin{theorem}[Small budgets]\label{thm:short}
Fix an integer $r=h-1\ge2$. For any finite domain, any class with $\hy(\HH)\le h$ and $1\le k\le n$, deterministic ticketed space $O_r(k^{r-1/r})$ suffices. This is worst-case tight even for intersection-closed classes of hollow star number $h$, fixed error below $1/2$ and $|\XX|\le n^2$ whenever $\log n\ge C_r k^{r+1}$ for a sufficiently large $C_r$.
\end{theorem}

\textbf{Why the rank bound matters.} Take $k$ public controls. For each $\lfloor k/2\rfloor$-subset $P$ of them, create a marker $x_P$ and a dummy $y_P$. Use the class of supports avoiding every $P\cup\{x_P\}$. Include all controls and, independently for each $P$, either $x_P$ or $y_P$, all positive. Retaining just $P$ among the controls tests its bit. Lemma~\ref{lem:info} gives $\Omega_\delta(\binom{k}{\lfloor k/2\rfloor}/k)$ space for large $k$ and sufficiently large $n$. Here the hollow star number grows with $k$.

\textbf{Reducing the conflict family.} A sunflower with core $P$ consists of edges containing $P$ with pairwise disjoint, nonempty remainders after removing $P$. Call $P$ heavy if $|P|=j<h$ and it has such a sunflower of more than $a_j=(h+1)^j k$ original edges. Any hitting set of size at most $k$ must meet every heavy core. Let $\mathcal F$ consist of the inclusion-minimal members of the original family augmented by all heavy cores. It has exactly the same hitting sets up to size $k$. This step concerns space only. One can enumerate the candidate sunflowers without a time bound. One central bit flags an empty core, in which case every allowed request leaves an inconsistency.

We claim that there are $O_h(k^s)$ members of $\mathcal F$ of each size $1\le s\le h$. Consider any proper subset $P$ of a member. It cannot be heavy. Take a maximal family of disjoint nonempty remainders of original edges containing $P$ and write $U$ for their union. Then $|U|\le h a_{|P|}$. Every $Q\in\mathcal F$ strictly containing $P$ meets $U$ outside $P$. For original $Q$ this follows by maximality. For a heavy $Q$ disjoint from $U$, every petal of its sunflower would have to meet $U$, impossible since $a_{|Q|}>h a_{|P|}$. Starting at the empty set and branching over $U$ therefore reaches every member of size $s$ in at most $s$ steps with $O_h(k)$ choices at each step.

\begin{lemma}[Storing weighted subsets]\label{lem:weight}
For fixed $s\ge2$, suppose each $s$-subset of the users has a nonnegative integer weight, of total at most $M\ge1$. There are per-user strings of $O_s(M^{1-1/s})$ bits from which the weight of any $s$-subset can be read using just the strings of those $s$ users.
\end{lemma}
\begin{proof}
Rank vertices of positive weighted degree in nonincreasing order, breaking ties arbitrarily. A vertex of rank $i$ has degree at most $sM/i$. Store its rank and the weights of the $s$-sets completed by $s-1$ earlier vertices, in public order on ranks. A zero-degree vertex receives a special flag. The number of vectors on $N_i=\binom{i-1}{s-1}$ coordinates of sum at most $W_i=\lfloor sM/i\rfloor$ is $\binom{N_i+W_i}{W_i}$. Use the index of the vector in this list. Taking $x=i/M^{1/s}$ and $B=M^{1-1/s}$ gives $N_i\le Bx^{s-1}$ and $W_i\le sB/x$. For $x\le1$ the log of the count is $O_s(Bx^{s-1}(1+|\log x|))$ by the binomial bound with $N_i$. For $x>1$ the bound with $W_i$ gives $O_s(B(1+\log x)/x)$. Both are $O_s(B)$, including the rank since $i\le sM$. If any queried vertex has the zero flag, return zero. Otherwise read the entry at the largest rank.
\end{proof}

\textbf{Finishing the upper bound.} Write $d_R=|\{Q\in\mathcal F:R\subseteq Q\}|$. Store $d_\varnothing$ centrally. For $1\le s\le r$ store both $d_R$ and $\ind\{R\in\mathcal F\}$ for $|R|=s$ by Lemma~\ref{lem:weight}, using direct counts for $s=1$. Since $\sum_{|R|=s} d_R=\sum_{Q\in\mathcal F}\binom{|Q|}{s}$, both tables admit the public bound $M=2^h\sum_{a=0}^h\prod_{j=0}^{a-1}(h a_j)=O_h(k^h)$ by the branching argument. Thus the largest cost is $O_h(k^{h(1-1/r)})=O_h(k^{r-1/r})$. A returned $h$-set belongs to $\mathcal F$ exactly when it is an original conflict containing no smaller member of $\mathcal F$. This is decidable from its records and strings. Hence all terms of $\sum_{R\subseteq I,\,|R|\le h}(-1)^{|R|}d_R$ are available. This sum counts surviving members exactly.

\subsection{Why long inputs can force larger tickets}\label{sec:gip}
We prove the lower bound of Theorem~\ref{thm:short}. A deletion query returns the values of the deleted records for free. A counting argument that treats these values as public constants would miss a source of information. We first build a family of queries, then bound what \emph{all} their predictors can infer from those values.

\textbf{An explicit family of requests.} For large $k$, set $s=\lfloor(k/h)^{1/r}\rfloor$ and $m=s^r$. We use $N=m+rsm$ named positions, in a public order. There is one center $a$ for each $a=(a_1,\ldots,a_r)\in[s]^r$, and $rs$ disjoint groups $V_{j,b}$ of $m$ vertices each, for $j\in[r]$ and $b\in[s]$. For each center $a$, form all sets
\[
 e=\{a,v_1,\ldots,v_r\},\qquad v_j\in V_{j,a_j}.
\]
Write $\mathcal D$ for these sets and $B=|\mathcal D|=m^{r+1}$. For $e$ as above, the request $I_e$ deletes every center other than $a$ and all vertices of the $r$ selected groups except $v_1,\ldots,v_r$. Its size is $(r+1)(m-1)\le k$. The requests satisfy
\[
 I_e\cap e=\varnothing,\qquad 1\le |I_e\cap f|\le h-1\quad(f\in\mathcal D,\ f\ne e).
\]
Indeed, if $f$ uses the same center then it loses at least one vertex but retains the center. If it uses a different center $a'$, it loses that center but retains a vertex in a group $V_{j,a'_j}$ with $a'_j\ne a_j$.

\textbf{Example.} When $h=3$ and $k=12$, there are four centers $(a_1,a_2)\in[2]^2$ and four groups of four vertices each. The $20$ positions support $64$ requests. To isolate a triple, delete the three other centers and three vertices from each of its two groups. Every other triple loses at least one position and keeps at least one.

\textbf{The class and the input distribution.} Take $w=2^{2h-1}B$. The domain contains every $(i,x)$ for $i\in[N]$ and $x\in\{0,1\}^w$. Define the generalized inner product \citep{bns} by
\[
 G(x_1,\ldots,x_h)=\bigoplus_{b=1}^w \prod_{j=1}^h x_{j,b}.
\]
For each $e\in\mathcal D$ and every choice of strings on its positions, forbid the set $\{(i,x_i):i\in e\}$ precisely when $G((x_i)_{i\in e})=1$. Hypotheses are indicators of subsets containing no forbidden set. This fixes one public intersection-closed class before sampling. Its hollow star number is $h$. Without contradictory labels the positive support itself works unless it contains a forbidden set. Each forbidden set with all positive labels is minimal, and one exists by using the first unit vector throughout. All points at noncenter positions are shattered, so this construction gives no constant VC bound.

Draw independent uniform strings $X_i$ and label every $(i,X_i)$ positive. Only $e$ among the members of $\mathcal D$ survives $I_e$. Thus the correct answer is $1-Y_e$, where $Y_e=G((X_i)_{i\in e})$. We have $N=\Theta_r(k^{1+1/r})$ and $B=\Theta_r(k^{r+1})$. Since $w=O_r(k^{r+1})$, the stated condition on $\log n$ ensures $N\le n$ and $|\XX|=N2^w\le n^2$.

\textbf{Accounting for the returned values.} Let $V$ be the actual ordered tuple of central state and all $N$ tickets. For each $e$, use a deterministic predictor of $Y_e$ from the authorized view with average error at most $\delta$. Such predictors exist by minimizing average error under the joint law of the sample and randomized training, since the original decoder (with its output complemented) achieves this error. Fix their values on invalid views as well.

For any hypothetical tuple $\tau$, supply the corresponding state and requested tickets to each predictor. Write $\widehat Y_e^\tau(X_{I_e})$ for its prediction and $E_e^\tau=\widehat Y_e^\tau\oplus Y_e$. Here $X$ retains its original product law. In particular we never condition on $V=\tau$. We will show that each error vector $z\in\{0,1\}^B$ satisfies $\Pr[E^\tau=z]\le 2^{1-B}$, uniformly in $\tau$.

\textbf{A parity bound.} Fix a nonempty $J\subseteq\mathcal D$ and choose $e\in J$. Condition on all strings outside $e$ and denote the $h$ remaining independent strings by $x_1,\ldots,x_h$. Every prediction in $J$ omits at least one $x_j$, since no $I_f$ contains $e$. Each other true bit $Y_f$ also omits a coordinate, since $f\ne e$ and both sets have size $h$. Assign each such sign to any coordinate it omits, and multiply signs assigned to the same coordinate. This factors the parity sign as
\[
 (-1)^{\sum_{f\in J}E_f^\tau}=F(x)\prod_{j=1}^h g_j(x_{-j}),\qquad F(x)=(-1)^{G(x)}.
\]
Here $x_{-j}$ omits $x_j$ and the $g_j$ are arbitrary signs. This is the point at which the upper bound $|I_f\cap e|<h$ is essential.

We give the repeated Cauchy--Schwarz argument for generalized inner product \citep{bns,vw}. After duplicating the first $j$ variables, let $x^\omega=(x_1^{\omega_1},\ldots,x_j^{\omega_j},x_{j+1},\ldots,x_h)$ for $\omega\in\{0,1\}^j$, using independent copies. Define
\[
 H_j=\prod_{\omega\in\{0,1\}^j}
       \left(F(x^\omega)\prod_{i>j}g_i((x^\omega)_{-i})\right).
\]
In $H_{j-1}$ none of the copies of $g_j$ depends on $x_j$. Write their product as $A$ and the remaining product as $D$. With $y$ denoting all current variables except $x_j$, we have
\[
 |\mathbb E H_{j-1}|^2
 =|\mathbb E_y A(y)\mathbb E_{x_j}D(y,x_j)|^2
 \le\mathbb E_y |\mathbb E_{x_j}D(y,x_j)|^2=\mathbb E H_j .
\]
The last equality introduces two independent copies of $x_j$. After $h$ steps, distributivity over $\FF_2$ gives $H_h=(-1)^{G(x_1^0\oplus x_1^1,\ldots,x_h^0\oplus x_h^1)}$. The arguments are independent uniform strings. At each bit the product is one with probability $2^{-h}$, independently across bits. Consequently
\[
 |\mathbb E H_0|\le(1-2^{1-h})^{w/2^h}\le\exp(-w/2^{2h-1})\le2^{-B}.
\]
This bound is uniform in the strings we conditioned on. Expanding $\ind\{E^\tau=z\}$ in parity characters gives
\[
 \Pr[E^\tau=z]=2^{-B}\sum_{J\subseteq\mathcal D}
    \mathbb E(-1)^{\sum_{e\in J}(E_e^\tau+z_e)}
 \le 2^{-B}\big(1+(2^B-1)2^{-B}\big)\le2^{1-B}.
\]

\textbf{Returning to the actual encoding.} Let $E=E^V$. For every $\tau,z$,
$\Pr[V=\tau,E=z]\le\Pr[E^\tau=z]\le2^{1-B}$. Thus $H(V,E)\ge B-1$. On the other hand, $H(E_e)\le\bits(\delta)$ for each request, so
\[
 B-1\le H(V)+\sum_e H(E_e)
 \le c+1+N(t+1)+B\bits(\delta).
\]
This argument needs only the marginal error guarantee for each request. Neither the target bits nor the errors need to be independent. Since $B/N=m^r/(1+rs)$, we obtain $\max\{c,t\}=\Omega_{r,\delta}(k^{r-1/r})$. For bounded $k$, use a class with one forbidden $h$-set. Include that set and either a duplicate of its first point or a neutral point, all positive. Deleting the first occurrence distinguishes these samples.

\textbf{Other budgets.} Applying this construction at the smaller budget $\min\{k,\lfloor(\log n/C_r)^{1/(r+1)}\rfloor\}$ gives $\Omega_{r,\delta}(\min\{k^{r-1/r},(\log n)^{1-1/r}\})$ for large $n$. The condition on $\log n$ is sufficient for matching the upper bound. Its necessity remains open.

\section{Returning a Proper Empirical Risk Minimizer}\label{app:erm}
\citet[Corollary~G.9]{cg} give a ticketed space lower bound for empirical risk minimization over halfspaces. We study classes for which the deletion budget and the learning dimensions are fixed as the sample size grows, with hollow star number two. Corollary~\ref{cor:prediction} preserves a small number of mistakes or a small conflict bound. Here the number of deletions itself is constant. The required output is a full minimizer. The proof uses only the identity of the unique optimum after each of the specified requests, so it applies under any tie-breaking convention. As in Section~\ref{sec:model}, auxiliary information retained by the learner is charged.
\begin{proposition}\label{prop:erm}
For every fixed $j\ge2$ there are classes of hollow star number two, VC dimension $j$ and Littlestone dimension at most $j+1$, with polynomial-size domains, for which returning a proper empirical risk minimizer after $j$ deletions requires $\Omega_j(n\log n)$ central bits and $\Omega_j(n^{1-1/j}\log n)$ ticketed space. The bounds allow constant error below $1/2$.
\end{proposition}
\begin{proof}
Use controls $u_{a,b}$ for $(a,b)\in[j]\times[m]$ and options $p_{s,v}$ for $(s,v)\in[m]^j\times[m]$. Include a hypothesis for every pattern with at most one negative control per group and all options negative. Also include $f_{s,v}$, which labels exactly $u_{a,s_a}$ negative in each group and makes $p_{s,v}$ the only positive option.

A positive option fixes the hypothesis, giving a two-record witness to any inconsistency. Otherwise only opposite labels or two negative controls in one group can conflict. One control per group is shattered. No shattered pair contains an option or two controls of one group. In a shattered tree of depth $j+2$, the first $j+1$ nodes along the all-negative path would have to be controls, since a positive option fixes the hypothesis. No group can appear twice along this path, a contradiction.

Draw independent uniform $V_s\in[m]$. Include every control and just the option $p_{s,V_s}$ for each $s$, all labeled one. Before deletion the support of all controls is the unique optimum, independently of the symbols. An option-bearing hypothesis gives up $j\ge2$ correct control labels to gain at most one correct option. Delete $u_{a,s_a}$ for all $a$. The unique minimizer is $f_{s,V_s}$. It fits all surviving controls and one option. Every other hypothesis fits no option or misses a surviving control, hence makes at least one more mistake. Thus the output identifies $V_s$. For a uniform $m$-ary symbol recoverable with error at most $\delta$, the conditional entropy given the pooled message is at most $\bits(\delta)+\delta\log(m-1)$ by conditioning on the error indicator. Summing as in Lemma~\ref{lem:info} gives $\Omega(m^j\log m)$ bits in the state and the $jm$ control tickets together. Taking $m=\lfloor(n/2)^{1/j}\rfloor$ fits $jm+m^j\le n$ for sufficiently large $n$ and yields the claims.
\end{proof}

This lower bound relies on a one-record difference in empirical error. It leaves open the effect of allowing constant excess risk.

\section{Finite Verification of the Constructions}\label{app:tests}
The arguments in this paper are mathematical. The Python programs in the \texttt{checks} directory at the repository root check selected steps on finite instances. To reproduce them use Python 3.10 or later with the standard library and run \texttt{python3 run\_checks.py} from that directory. The assertions compare independent calculations of the same quantity. The programs do not construct the asymptotic covering family of Lemma~\ref{lem:eisenstat} or simulate the complete space-optimal scheme.

\textbf{Marker encodings and graph invariants.}
The program \texttt{check\_core.py} enumerates all bit arrays at $(r,m)=(2,3),(2,4),(3,2)$ using explicit small families that allow overlapping unions. It tests each deletion against the full list of hypotheses. Separately it enumerates the $64$ simple graphs on four indexed vertices. For each matching $M_G$, it considers all sets $C$ for which $V(M_G)\cup C$ is a vertex cover. It then tries every $A_G\subseteq C$, every neighbor assignment $x_G$ on $A_G$ and every $C'$ containing all neighbors of $C\setminus A_G$. This includes descriptions that need not arise from the greedy scans. All $16$ deletion sets are checked for each description against direct edge inspection. This tests the logic of the unmarked decoder independently of the storage bounds.

\textbf{Simultaneous graph tests.}
The decoder in \texttt{check\_graphs.py} sees shared information, the returned records with their strings and the public predicates. The oracle has the full edge sets. The checks cover marked graphs, absent entries, degree tests and overlapping saturated sets, as well as the recursion and a privacy example. In \texttt{check\_packing.py} the messages are bit-packed and the decoder reconstructs shared data by polynomial interpolation. The tests vary the threshold separately to exercise the encoding at small sizes.

\textbf{Learning dimensions and predictions.}
The program \texttt{check\_consequences.py} checks the two small-support schemes, the duplication argument, and the identity for $J_a$ across all nonempty classes on a three-point domain with samples of at most four occurrences. It enumerates finite-field weights in selected repeated-input examples. The program \texttt{check\_anchor.py} enumerates the rank-three constructions with $m=2$ and verifies the dimensions, intersection closure and optimal predictions. The distinction between a single legal prediction and agreement across all optimal predictions is checked explicitly.

\textbf{Promises and budgets.}
The program \texttt{check\_near.py} checks chunk recovery, the inclusion--exclusion formula over a field and over the integers, and the grouped degree checks from Appendix~\ref{sec:near}. It models threshold reconstruction ideally. The program \texttt{check\_small\_budgets.py} tests the request design, the repeated Cauchy--Schwarz argument and the parity calculation of Appendix~\ref{sec:gip} on reduced examples. It includes counterexamples to conditioning on the actual encoding too early and to dropping the condition that no query reveal an entire target.

\end{document}